\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm,top=29mm,bottom=30mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{21,60,87}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Asymptotics of Hankel determinants of zeta values, including the constant term},pdfauthor={Sultan Zhanakhmetov}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\D}{\mathcal D}
\newcommand{\C}{\mathcal C}

\newcommand{\N}{\mathbb N}

\newcommand{\trp}{\mathsf T}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\arsh}{\operatorname{arsinh}}
\newcommand{\arch}{\operatorname{arcosh}}
\newcommand{\arth}{\operatorname{artanh}}
\newcommand{\sg}{\sigma_3}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\smat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\begin{document}

\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Asymptotics of Hankel determinants of\\[3pt]
zeta values, including the constant term\par}
\vspace{1em}
{\large Sultan Zhanakhmetov}\\[3pt]
\small \href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}
\quad\texttt{sultan.zhanakhmetov@gmail.com}\\[5pt]
29 December 2026
\end{center}
\begin{abstract}
We study the determinants $D_n(b)=\det[\zeta(i+j+b)]_{i,j=1}^n$ for $b=0,1$.
For $b=0$ we obtain the multiplicative constant
$3^{1/8}2^{1/6}\exp(1/12)\mathcal A^{-3}$ in the normalization with
center $n+1/2$, where $\mathcal A$ is the Glaisher--Kinkelin constant.
The proof varies a Hurwitz parameter from zero to $n^2/L$. At the latter scale we
evaluate an endpoint determinant by comparison with the two ends of a finite
uniform grid. On the intervening range we estimate a discrete Riemann--Hilbert
problem with a shrinking Airy disk. We determine the
$1/n$ corrections to $\log D_n(0)$ and $\log D_n(1)$, respectively
$-1/(24n)$ and $5/(12n)$, with errors of order $n^{-2}$. We also
derive three terms for each parity of the Stieltjes coefficients
and for both monic recurrence coefficients.
\end{abstract}

\section{Introduction and results}
For $b=0,1$ put
\[
 D_n(b)=\det[\zeta(2+b+i+j)]_{0\le i,j<n},\qquad D_0(b)=1 .
\]
These are Gram determinants on the reciprocal integers. Throughout,
$\log$ denotes the natural logarithm. Write
\[
 M_b(n)=-n^2\log n+(\tfrac32-\log 2)n^2+
 (b+1)n(1-\log(2n))-\tfrac14\log n .
\]
\begin{theorem}\label{main}
As $n\to\infty$,
\begin{align}
 \log D_n(b)&=M_b(n)+c_b+\frac{\alpha_b}{n}+O(n^{-2}),\label{mainlog}\\
 c_0&=3\zeta'(-1)-\tfrac1{12}\log 2+\tfrac18\log 3-\tfrac16,
 & c_1&=c_0-\tfrac12\log 6.\nonumber
\end{align}
Here $\alpha_0=-1/24$ and $\alpha_1=5/12$. In particular, writing $\log\mathcal A=1/12-\zeta'(-1)$, we have
\begin{equation}\label{center}
 D_n(0)\sim d^{(0)}
 \left(\frac{e^{3/2}}{2n+1}\right)^{(n+1/2)^2},\qquad
 d^{(0)}=\frac{3^{1/8}2^{1/6}e^{1/12}}{\mathcal A^3}.
\end{equation}
\end{theorem}
\begin{theorem}\label{ratios}
For equal sizes and different weights,
\begin{equation}\label{ratio}
 \frac{D_n(1)}{D_n(0)}
 =\frac1{\sqrt6}\left(\frac e{2n}\right)^n
 \left(1+\frac{\rho}{n}+O(n^{-2})\right),\qquad \rho=\frac{11}{24}.
\end{equation}
For three consecutive sizes and a fixed weight,
\begin{equation}\label{second}
 \log\left(4n^2\frac{D_{n+1}(b)D_{n-1}(b)}{D_n(b)^2}\right)
 =-\frac{b+1}n+\frac{\beta_b}{n^2}+O(n^{-3}),
 \qquad \beta_0=\beta_1=\frac5{12}.
\end{equation}
\end{theorem}

\subsection{Background and scope}
Monien \cite{Monien} developed the discrete gas description for Dirichlet
series and discussed the numerical asymptotics attributed to Zagier.
Haynes and Zudilin \cite{HZ} studied bounds for Hankel determinants of zeta
values. Green and Wen \cite[eqs.~(3.10)--(3.11)]{GW} gave centered
expansions and reported $0.66367$ for the first constant, in place of
the earlier estimate $0.351466738331\ldots$ attributed to Zagier
by Monien \cite[pp.~1--2]{Monien} and Finch \cite[p.~2]{Finch}. Formula \eqref{center}
gives $0.6635978028735857\ldots$.
The shape of the centered expressions and the relative factor for the
shifted determinant already occur in \cite{GW}. Our purpose is to evaluate
the constant and give a proof with error bounds. We do not claim the
full expansions printed there. Section~\ref{compare} compares the indices
and coefficients explicitly.

Corollary~\ref{sfcor} gives the first three terms of each of the
two Stieltjes coefficient expansions and of both monic recurrence
coefficients. Section~\ref{stieltjes} compares the conventions with
the experimental series in Monien's Oberwolfach report \cite[p.~1829]{OWR}.

The constraint on the density is familiar from discrete orthogonality
\cite{Rakh,DS}. We use the deformation method of Deift and Zhou
\cite{DZ}, discrete interpolation as in \cite{BKMM}, and endpoint
techniques of \cite{KMVV,Van}. Here the lattice accumulates at zero.
At the opposite end the band approaches the last nodes as the parameter
increases. We give the interpolation factors and both local matrices below.
For a related use of saturation and edge matching on a Fourier grid, see
\cite[Part II]{Fourier}. No spectral asymptotics from that setting are required.

\subsection{Proof strategy}
A shift of all denominators gives an exact identity for a logarithmic
derivative. Section~\ref{global} bounds the error in its expansion by
$C/n^2$ up to a shift $n^2/L$. This leaves an integrated error at most
$2C/L$. Section~\ref{transition} treats the rest of the half-line by
an independent Gram determinant argument. The two expressions contain the
same terms $-L/2-L^2/24$. Their cancellation permits the successive limits
$n\to\infty$ and $L\to\infty$. This proves the constant with an $o(1)$
error. We obtain the rate in \eqref{mainlog} separately from the
fixed-weight norms in Section~\ref{fixed}.

\paragraph{Notation and conventions.}
Matrix indices start at zero in $D_n(b)$, while reciprocal nodes
are indexed by $m\ge1$. Here $b$ shifts the zeta argument and
$\lambda=nr$ is a scale parameter. In particular $D_n(b)$ is a moment
determinant throughout, including at $b=0$.
The following correspondences with \cite[Part II]{Fourier} concern
the roles of the matrices. Their normalizations depend on the problem.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Role & Here & Fourier sampling \\
\midrule
Meromorphic matrix & $Y(z)= (I+O(z^{-1}))z^{n\sg}$ & $Y(\infty)=I$ \\
Outer solution & $N$ & $P_o$ \\
Local solutions & $P_B$ (Bessel), $P_A$ (Airy) & $P_{\rm loc}$ (Airy) \\
Error before constant conjugation & $\mathcal R$ & $\mathcal R$ \\
\bottomrule
\end{tabular}
\end{center}
The jump convention $X_+=X_-J_X$ is the same. Here $T$ is the
normalization in Section~\ref{pole}. The additional transformations
depend on the region, as specified there.

\section{The shift and the interpolation matrix}
For $a\ge0$ define
\[
 F_n(a)=\log\det[\zeta(2+i+j,1+a)]_{0\le i,j<n}.
\]
Our convention is $\zeta(k,1+a)=\sum_{m\ge1}(m+a)^{-k}$.
The Vandermonde identity for reciprocal nodes and Cauchy--Binet give
\begin{equation}\label{gas}
 e^{F_n(a)}=\sum_{1\le m_1<\cdots<m_n}
 \prod_{j<k}(m_k-m_j)^2\prod_{j=1}^n(m_j+a)^{-2n}.
\end{equation}
Indeed each node contributes $-2(n-1)$ powers from the squared
Vandermonde and two further inverse powers from the measure. Finite
truncation followed by monotone convergence justifies the identity.
Normalize the summands to probabilities. Put $a=ns$ and
\[
 z_m=\frac{n}{m+ns},\qquad \rho_m=\frac{z_m^{b+2}}n .
\]
We use $b=0$ for $s\ge0$ and also $b=1$ at $s=0$.
The variables $n,s,b$ are held fixed when taking polynomial norms.
For monic orthogonal polynomials $P_j$ let $k_j=\sum_m\rho_m P_j(z_m)^2$.
With $\sg=\diag(1,-1)$ set
\[
 C(P)(z)=\frac{1}{2\pi\ii}\sum_{m\ge1}\frac{\rho_mP(z_m)}{z_m-z},
 \quad
 Y=\mat{P_n}{C(P_n)}{\kappa P_{n-1}}{\kappa C(P_{n-1})},
 \qquad \kappa=-2\pi\ii/k_{n-1}.
\]
The determinant is identically one. Indeed the difference quotient in
its expansion is polynomial in $z$, and orthogonality gives at infinity
\[
 Y=(I+Y_1/z+O(z^{-2}))z^{n\sg},\qquad
 (Y_1)_{12}=-k_n/(2\pi\ii).
\]
The residue of column two at $z_m$ is $-\rho_m/(2\pi\ii)$ times column one.
For $s=0$, scaling the monic polynomial and measure gives
\begin{equation}\label{normscale}
 k_n=n^{2n+b+1}h_n(b),\qquad h_n(b)=D_{n+1}(b)/D_n(b).
\end{equation}

\begin{lemma}\label{diff}
For $b=0$,
$\frac{d}{ds}F_n(ns)=2n(Y_1)_{11}$.
\end{lemma}
\begin{proof}
The logarithmic derivative of a summand of \eqref{gas} is
$-2n\sum_j z_{m_j}$, bounded in modulus by $2n^3$ for fixed $n$.
The ensemble is also proportional to
$\prod_{j<k}(z_{m_k}-z_{m_j})^2\prod_j\rho_{m_j}$.
Its mean characteristic polynomial is $P_n$. Indeed, adjoining the
variable $z$ to one Vandermonde and integrating against $z^j$ gives,
by antisymmetrization, a determinant with repeated rows for $j<n$.
The polynomial is monic. Its coefficient of $z^{n-1}$ proves the claim.
\end{proof}

\section{A constrained density and its phases}\label{phase}
Put
\[
 r=\sqrt{1+s^2}-s,\quad B=2r,\quad t=z/B,\quad
 d_0=1-r^2,\quad s=\frac{1-r^2}{2r},\quad \lambda=nr .
\]
For $0<l\le1$ write $B_l=2/(s+\sqrt{s^2+l^2})$.
Let $\mu$ be the mixture with measure $dl$ of the arcsine probabilities
$dx/(\pi\sqrt{x(B_l-x)})$ on $[0,B_l]$. For $s>0$ its first moment is
\begin{equation}\label{moment}
 m(s)=\int_0^1\frac{dl}{s+\sqrt{s^2+l^2}}
 =\log\frac{1+r}{1-r}-r .
\end{equation}
Rationalization and integration by parts give $\arsh(1/s)-r$.
Let $v=B/B_l$, so $l^2=v(v-d_0)/r^2$. The density in the $t$ coordinate is
\begin{equation}\label{density}
 p(t)=\frac{1}{\pi\sqrt t}
 \int_{d_0}^{\min(1,1/t)}\frac{f(v)}{\sqrt{1-vt}}\dd v,\qquad
 f(v)=\sqrt v\,l'(v)=\frac{2v-d_0}{2r\sqrt{v-d_0}},
\end{equation}
with zero density for $1/t<d_0$. If the upper limit is $1/t$,
substitution $v=d_0+(1/t-d_0)y$ and the first two beta integrals
give $p(t)=1/(Bt^2)$. This is the node density divided by $n$.
Thus $(0,1)$ is a band and $(1,1/d_0)$ is saturated, with infinite
right endpoint when $s=0$.

Define
\[
 c_s^{\rm pot}=\int_0^1\log(B_l/4)\dd l,\quad
 g(z)=\int\log(z-x)\dd\mu(x),\quad G=g-c_s^{\rm pot} .
\]
Principal logarithms are used away from their cuts. The arcsine potential
is $\log(B_l/4)$ on its interval and exceeds this by
$2\arch\sqrt{x/B_l}$ to its right. This follows by integrating the
Cauchy transform $1/\sqrt{z(z-B_l)}$ from infinity. Consequently
$\Re G=0$ on the band and $\Re G>0$ on the saturated interval.
These are also the variational inequalities for maximizing logarithmic
energy under the upper constraint. Only the stated identities and signs
will be used. We have $c_0^{\rm pot}=1-\log2$,
distinct from the determinant constant in \eqref{mainlog}.

The upper boundary value of $\Im G$ is $\pi\mu([x,\infty))$.
In the upper and lower half-planes, respectively, set
\[
 H=G\mp\ii\pi\quad\text{near }0,\qquad
 \Phi=G\mp\ii\pi(1/z-s)\quad\text{near }B .
\]
We write phases as functions of $t$ when the argument is $Bt$.
We use the displayed upper and lower formulas for $\Phi$ also on
the exterior lips, by continuation in the respective half-planes.
At the left endpoint, $u_0=\sqrt{-t}>0$ on the negative axis and
\begin{equation}\label{hardphase}
 H=2\int_0^1\arsh(u_0\sqrt v)\dd l=h_0u_0+O(u_0^3),
 \qquad h_0=2(1-r^2/3).
\end{equation}
Indeed $\int f(v)\dd v=1-r^2/3$ over $[d_0,1]$.
This analytic expansion is uniform in $r$. At the right endpoint
$\Phi$ continues across the saturated interval and vanishes at $1$.
The upper value on the band is
$-\ii\pi\int_t^1[(Bx^2)^{-1}-p(x)]\dd x$.
Using the missing integral from $1$ to $1/t$ in \eqref{density} gives
\begin{align}
 \Phi'(t)&=\tfrac12 h(t)\sqrt{(t-1)/t},&
 h(t)&=\frac2t\int_0^1
 \frac{f(1+(1-t)y/t)}{\sqrt{1-y}}\dd y,\label{softphase}\\
 h:=h(1)&=\frac{2(1+r^2)}{r^2},&
 h':=h'(1)&=-h-\frac{2(3r^2-1)}{3r^4}.\nonumber
\end{align}
The square root is positive to the right. In particular the sign of
$\Phi$ there is positive.

\section{Pole removal and the outer solution}\label{pole}
Boundary values satisfy $X_+=X_-J_X$, with the plus side on the left
of an oriented arc. Real intervals and both lips of the band are oriented
to the right. Circles bounding local disks are clockwise.
Write $U(a)=I+a e_{12}$, $L(a)=I+a e_{21}$,
$J(v)=\smat0v{-1/v}0$, $J=J(1)$ and $v_b=z^b$.
Use the following scalar functions:
\begin{align}
 w&=n/z-ns,\qquad E=e^{2\pi\ii w},\qquad
 D=\sqrt{2\pi n}\,\frac{\exp(-w\log(-w)+w)}{\Gamma(1-w)},\nonumber\\
 A(w)&=\frac{\Gamma(w)e^w w^{1/2-w}}{\sqrt{2\pi}},\qquad
 d=\sqrt{\frac{-z}{1-sz}}\,A(w),\qquad
 W=\frac{z^{b+1}}{1-sz}A(w)^2 .\label{scalars}
\end{align}
The square root in $d$ is positive on $z<0$. Equivalently, take $\sqrt{-n/w}$ with the principal root.
The reflection formula gives $D=d(1-E^{\mp1})$ above and below.
We use $W$ on the band and its continuation near $B$, never across
$w=0$ on the positive real axis.

Let $D_\infty=\sqrt{2\pi n}(ns)^{ns}e^{-ns}/\Gamma(1+ns)$ with the
limiting value $\sqrt{2\pi n}$ at zero. Define
\[
 \mathcal B=(D_\infty e^{-nc_s^{\rm pot}})^{\sg}Y,\qquad
 T=\mathcal B(e^{nG}D)^{-\sg}.
\]
For $s>0$, $T=I+T_1/z+O_{n,s}(z^{-2})$ and
\begin{equation}\label{YtoT}
 (Y_1)_{11}=-nm(s)+n[\psi(1+ns)-\log(ns)]+(T_1)_{11},
\end{equation}
where $\psi=\Gamma'/\Gamma$. Indeed $\partial_w\log D=\psi(1-w)-\log(-w)$.
For $s=0$ the first moment diverges. In that case the combination
$n(g-\log z)+\log(D/D_\infty)$ extends across the positive tail near
infinity: the jumps $2\pi\ii n/z$ and $-2\pi\ii n/z$ cancel.
It tends to zero since $g-\log z=O((1+\log|z|)/|z|)$ by splitting
the density $x^{-2}$ at $|z|/2$ and $2|z|$ and integrating the
logarithmic singularity on the middle interval. The singularity at
infinity is removable. Thus by \eqref{normscale}
\begin{equation}\label{hT}
 h_n(b)=-\ii n^{-2n-b-2}e^{2n(1-\log2)}(T_1)_{12}\qquad(s=0).
\end{equation}

\subsection{Two interpolation formulas}
Set
\[
 c_+=\frac1{1-E},\quad c_-=\frac E{1-E},\qquad
 q_+=\frac{E^{-1}-1}{v_b},\quad q_-=\frac{1-E}{v_b}.
\]
The subscripts here denote choices in the upper and lower half-planes.
Since $E'(z_m)=-2\pi\ii n/z_m^2$, the residues of $v_b c_\pm$
are $\rho_m/(2\pi\ii)$, and $q_\pm'(z_m)=2\pi\ii/\rho_m$.
Consequently both
\[
 V=\mathcal B U(v_b c_\pm)e^{-nG\sg},\qquad
 X_{\rm sat}=\mathcal B L(q_\pm)(e^{nG}D)^{-\sg}
\]
remove the poles at the positive integer values of $w$.
The first formula is local. Its use in the right half of the hard
disk and in the band lenses requires no continuation across a real
point with $w$ a nonpositive integer. Indeed the only real nodes of
the interpolation factor $1/(1-E)$ in these regions have $w>0$.
For example, the spurious pole at $z=1/s$ for $s>0$ is outside these
regions. In the second formula the first column before division
by $D$ has a zero, and the zero of $D$ cancels the pole of column two.

In the upper and lower band lenses put
\[
 S=V L(\mp e^{-2nG}/v_b),\qquad X_{\rm band}=S d^{-\sg}.
\]
In the hard disk outside the lenses use $S=V$ for $\Re z>0$ and
$S=\mathcal B e^{-nG\sg}$ for $\Re z<0$. The change on the imaginary
axis is retained as an error jump. On the band, $G_+=-G_-$ and
$c_+-c_-=1$. The jump of $V$ has entries
$(e^{-2nG_+},v_b;0,e^{2nG_+})$ in row order. Left multiplication by
$L(-e^{2nG_+}/v_b)$ and right multiplication by
$L(-e^{-2nG_+}/v_b)$ give $J(v_b)$. Hence $X_{\rm band}$ has jump
$J(W)$, since $d_+d_-=W/v_b$.

Direct multiplication using $D/d=1-E^{\mp1}$ gives
\begin{align}
 X_{{\rm sat},+}&=X_{{\rm sat},-}L(-W^{-1}e^{-2n\Phi})
                 &&(1<t<1/d_0),\label{satjump}\\
 X_{\rm band}&=X_{\rm sat} U(\pm W e^{2n\Phi})
                 &&\text{near the soft edge}.\label{lensjump}
\end{align}
For the sign in \eqref{satjump}, $q_+-q_-=
-(1-E)(1-E^{-1})/v_b$, and the product $D_+D_-$ contains
$(1-E)(1-E^{-1})$ with positive sign. For $t>1/d_0$ the lower
entry of the jump is instead
\begin{equation}\label{voidjump}
 (E+E^{-1}-2)e^{-2nG}/(v_bD^2).
\end{equation}
At $w=0$, $w\log(-w)\to0$ and the numerator has a double zero.
All formulas on the open real arcs are understood after cancellation
at integer nodes. In particular, $w(B)=\lambda/2$ may itself be an
integer. For such a node, in the first construction the singular part
of column two cancels identically. In the second, the first column
before division vanishes at least to order one while $D$ has a simple
zero. These one-sided bounds also hold at a node lying on a local
circle. They require no lower bound on the distance of $\lambda/2$
from the integers.

\subsection{Choice of regions}
In the $t$-plane remove disks $|t|<\delta_B$ and
$|t-1|<\epsilon r^2$, with small fixed radii parameters.
Outside the disks use $X_{\rm band}$ between the band lips,
$X_{\rm sat}$ in a rightward sector with vertex $1$ and angles
$\pm\pi/4$, and $T$ elsewhere. In the soft disk use $X_{\rm sat}$
everywhere outside the lenses and $X_{\rm band}$ inside them. In the
hard disk use $S$. The lips are specified in Sections~\ref{local}
and \ref{global}. On exterior lips the change from $T$ to $X_{\rm band}$ is
\begin{equation}\label{extlip}
 U(v_b c_\pm e^{2nG}D^2)
 L(\mp v_b^{-1} e^{-2nG}D^{-2})(D/d)^{\sg}.
\end{equation}
The change from $T$ to $X_{\rm sat}$ is $L(q_\pm e^{-2nG}D^{-2})$.
These formulas specify all interfaces, with inverse matrices for
reverse crossings. In particular, on the parts of the soft circle
adjacent to $T$ this last factor must be included.

\subsection{Outer solution}
Write
\[
 \xi=\sqrt{1-1/t},\quad a_*=\sqrt\xi,\quad
 \varphi=\frac{1+\xi}{1-\xi},\qquad
 M=\mat{(a_*+a_*^{-1})/2}{(a_*-a_*^{-1})/(2\ii)}
 {-(a_*-a_*^{-1})/(2\ii)}{(a_*+a_*^{-1})/2}.
\]
Here $\xi,a_*\to1$ at infinity and $\Re\xi\ge0$.
Introduce
\begin{align}
 W_*&=\frac{z^{b+1}}{1-sz}\exp\frac{z}{6n(1-sz)},&
 d_*&=\sqrt{\frac{-z}{1-sz}}\exp\frac{z}{12n(1-sz)},\nonumber\\
 \D&=\frac{\sqrt{2r}}{r+\xi}
 \left(\frac z\varphi\right)^{b/2}
 \exp\frac1{6n(r+\xi)},&
 N&=\D_\infty^{\sg}M\D^{-\sg},\label{outer}
\end{align}
where $\D_\infty=\D(\infty)$ and the power is positive to the
right of the band. Since $\xi_-=-\xi_+$, $\varphi_-\varphi_+=1$
and $z/(1-sz)=2r/(r^2-\xi^2)$, we get $\D_+\D_-=W_*$.
Also $M_+=M_-J$, so $N_+=N_-J(W_*)$ and $N(\infty)=I$.
Writing $N=I+N_1/z+O(z^{-2})$ at infinity gives
\begin{align}
 (N_1)_{11}&=-\frac r{1+r}-\frac{r}{6n(1+r)^2} &&(b=0),\label{N11}\\
 (N_1)_{12}&=\frac{\ii}2\D_\infty^2,\quad
 \D_\infty=2^{-(b+1)/2}e^{1/(12n)} &&(s=0).\label{N12}
\end{align}
The distinction between $D$ of \eqref{scalars} and $\D$ of
\eqref{outer} will matter in the estimates.

\section{Local solutions and matching}\label{local}
We give the two matrix constructions to fix the signs of the residues.
All scalar asymptotic expansions below use the sectorial versions in
\cite[Secs.~9.2, 9.7, 10.28, 10.31, 10.34, 10.40]{DLMF}.
In matching coefficients we suppress the constant conjugation by
$\D_\infty^{\sg}$. Use $e_\pm=(1,\pm\ii)^\trp$, so $M e_\pm=a_*^{\pm1}e_\pm$.

\subsection{The hard endpoint}
Set $x=nH$, $q=(-z)^{b/2}$ positive on the negative axis and
\[
 \Psi_b(x)=\mat{I_b(x)}{-\ii K_b(x)/\pi}
 {-\pi\ii x I_b'(x)}{-x K_b'(x)},\quad
 M_B=\mat1{-\ii}{-\ii}1,\quad
 D_x=\diag(\sqrt{2\pi x},\sqrt{2/(\pi x)}).
\]
The Wronskian gives $\det\Psi_b=x(K_b I_b'-I_bK_b')=1$.
On the band $x_+=-\ii y$, $x_-=\ii y$ with $y>0$.
For integer $b$, continuation gives
\[
 I_b(-\ii y)=(-1)^b I_b(\ii y),\qquad
 K_b(-\ii y)=(-1)^bK_b(\ii y)+\ii\pi I_b(\ii y).
\]
The operator $x\,d/dx$ preserves these relations. The jump of $\Psi_b$
is $\smat{(-1)^b}1{0}{(-1)^b}$. Using $q_+q_-=v_b$,
$q_+/q_-=(-1)^b$, this becomes $U(v_b)$ for $\Psi_b q^{-\sg}$.
With $P^{\rm out}=N d_*^{\sg}$ define outside the lenses
\begin{equation}\label{PB}
 P_B=E_B\Psi_b(x)q^{-\sg}e^{-x\sg},\qquad
 E_B=P^{\rm out} q^{\sg} M_B^{-1}D_x .
\end{equation}
Inside the lenses multiply on the right by $L(\mp e^{-2x}/v_b)$.
Since $e^{-2x}=e^{-2nG}$, these are exactly the jumps of $S$ except
for the imaginary axis. The rays can be taken as preimages of
$\arg x=\mp 3\pi/8$ in the upper and lower half-planes.

The jump of $P^{\rm out}q^\sg$ is $J$. The columns of $M_B^{-1}$
are $e_+/2,\ii e_-/2$, with eigenvalues $\ii,-\ii$ under $J$.
The square roots in $D_x$ cancel these jumps. To check removability put
$\delta=\log(d_*q/\D)$. Near the negative axis,
\begin{equation}\label{delta}
 \delta=\frac12\log\frac{\xi+r}{\xi-r}
 +\frac b2\log\frac{\xi+1}{\xi-1}+\frac{\xi}{6n(r^2-\xi^2)}
 =(r+b-1/(6n))u_0+O(u_0^3).
\end{equation}
It is odd in $u_0$. After the constant left diagonal is removed,
the columns of $E_B$ are
\[
 \frac{\sqrt{2\pi x}}2(a_*\cosh\delta\, e_+
                  +a_*^{-1}\sinh\delta\,e_-),\qquad
 \frac{\ii\sqrt{2/(\pi x)}}2(a_*\sinh\delta\, e_+
                  +a_*^{-1}\cosh\delta\, e_-).
\]
Since $a_*=u_0^{-1/2}(1+u_0^2)^{1/4}$, both columns are analytic
in $u_0^2$, and
\begin{equation}\label{EBzero}
 \D_\infty^{-\sg} E_B(0)=
 \left[\frac{\sqrt{2\pi n h_0}}2 e_+,\quad
 \frac{\ii\{e_-+(r+b-1/(6n))e_+\}}{\sqrt{2\pi n h_0}}\right].
\end{equation}
This matrix has determinant one. In particular the second column contains
a component along $e_+$. For fixed $n$ the small-argument expansions
give a bounded first column before opening the lens and a second column
of size $O(1+|\log z|)$ for $b=0$ and $O(1)$ for $b=1$.

For matching put $p=(1-4b^2)/8$, $k=(4b^2-1)(4b^2-9)/128$.
Within a lens replace $\Psi_b$ by $\Psi_b L(\mp(-1)^b)$.
The top entry of the new first column is
$I_b(x)\pm(-1)^b\ii K_b(x)/\pi
 =\pm(\ii/\pi)K_b(e^{\pm\ii\pi}x)$ with the indicated continuation.
The lower entry follows by applying $-\pi\ii x\,d/dx$.
Thus a single exponential expansion applies also on the lips.
Outside the lenses the scalar coefficients after removal of the leading
factors in $I_b,K_b$ are $(1,p,k)$ and $(1,-p,k)$ in powers of $1/x$.
Differentiating the scalar expansions and multiplying by $M_B^{-1}D_x$
gives the matching relation
\begin{align}
 P_B(P^{\rm out})^{-1}
 &=I+M e^{\delta\sg}\left(\frac{C_1}{nH}+
            \frac{C_2}{n^2H^2}\right)e^{-\delta\sg}M^{-1}+O(n^{-3}),\label{BM}\\
 C_1&=\mat{p-1/4}{\ii/4}{\ii/4}{1/4-p},\qquad
 C_2=\mat{k-3p/4}{-3\ii p/4}{3\ii p/4}{k-3p/4}.\nonumber
\end{align}
The left side in \eqref{BM} is understood after the constant conjugation.
On the fixed circle $H$ is bounded away from zero by \eqref{hardphase}.
The scalar arguments stay in closed subsectors of validity after the
rotations, with one-sided values at cuts. The error is uniform in $r$.

Write $\delta=\delta_0+\delta_1/n$ and $B_0=M e^{\delta_0\sg}$.
The first two coefficients are
\begin{equation}\label{B12}
 B_1=B_0(C_1/H)B_0^{-1},\qquad
 B_2=B_0(C_2/H^2+\delta_1[\sg,C_1]/H)B_0^{-1}.
\end{equation}
They are meromorphic across the cut, since $JC_jJ^{-1}=(-1)^jC_j$
and $H$ changes sign. The commutator is $\ii J/2$.
In fact its contribution is regular at zero: $\delta_1/H$ is even and
regular, and $M e^{\delta_0\sg}J e^{-\delta_0\sg}M^{-1}$ is
$\cosh(2\delta_0)J+\sinh(2\delta_0)M\sg JM^{-1}$.
In the $e_\pm$ basis the off-diagonal factors in the last matrix are
constant multiples of $a_*^{\pm2}$; the odd hyperbolic sine removes the
possible pole in $u_0$. This term changes the interior solution at
second order but has no direct exterior principal part.
Finally $M=(a_*/2)e_+(1,-\ii)+O(a_*^{-1})$,
and $(1,-\ii)C_1(1,-\ii)^\trp=2p$. As $u_0^2=-t$,
\begin{equation}\label{Bres}
 \Res_{t=0}B_1=\frac{4b^2-1}{16h_0}\mat1{\ii}{\ii}{-1}.
\end{equation}

\subsection{The moving Airy disk}\label{airy}
Use $u=(t-1)/r^2$. By \eqref{softphase},
\[
 r^2h(1+r^2u)=\frac1{1+r^2u}\int_0^1
 \frac{1+r^2+2r^2 y}{\sqrt{1+y}\sqrt{1-v}}\dd v,
 \qquad y=-\frac{uv}{1+r^2u}.
\]
For $|u|<1/4$ we have $|y|\le1/3$. Uniform analyticity and integration give
\begin{equation}\label{Aphase}
 \Phi/r=u^{3/2}\big[\tfrac23(1+r^2)+O(u)\big],\quad
 F(u)=(3\Phi/(2r))^{2/3},\quad F'(0)=(1+r^2)^{2/3}.
\end{equation}
To specify the power in $F$, take $u^{3/2}$ with a cut on the negative
axis and write $\Phi/r=u^{3/2}g_A(u)$. The convention is
$F(u)=u(3g_A(u)/2)^{2/3}$ with the analytic power positive at zero.
Taking the principal power of the composite $3\Phi/(2r)$ separately
in each sector would introduce spurious cuts.
On a smaller disk the derivative stays within $1/2$ of its value at
zero, by Cauchy's estimates. Integration along segments gives injectivity
and uniform bounds for the inverse derivative. Take
$\zeta_A=\lambda^{2/3}F(u)$ and $x_A=2\zeta_A^{3/2}/3=n\Phi$.
On $|u|=\epsilon$ we have $|x_A|\ge(2/3)(\epsilon/2)^{3/2}\lambda$.

Conjugate by $X\mapsto J^{-1}XJ$ and put $V_A=1/W$ in this subsection.
Equations \eqref{satjump}--\eqref{lensjump} now give an upper jump
$U(V_Ae^{-2x_A})$ to the right, a central jump $J(V_A)$ and lower
jumps $L(V_A^{-1}e^{2x_A})$ on the lips. Write $\eta=\zeta_A$,
$\omega=e^{2\pi\ii/3}$ and
\[
 c_j(\eta)=\omega^j(\Ai(\omega^j\eta),\omega^j\Ai'(\omega^j\eta))^\trp .
\]
The Airy connection identity gives $c_0+c_1+c_{-1}=0$. Define $\Psi_A$
by its two columns:
\[
\begin{array}{c|c@{\qquad}c|c}
 \arg\eta&\Psi_A&\arg\eta&\Psi_A\\ \hline
 (0,2\pi/3)&(c_0,-c_{-1})&(-2\pi/3,0)&(c_0,c_1)\\
 (2\pi/3,\pi)&(-c_1,-c_{-1})&(-\pi,-2\pi/3)&(-c_{-1},c_1)
\end{array}
\]
Orient the positive ray outwards and the other rays inwards.
Column addition gives $U(1)$ to the right, $L(1)$ on the inclined rays
and $J$ to the left. The Wronskian is constant, equal to $\ii/(2\pi)$
by the asymptotics on the positive ray. Put
\[
 B_A=\mat1{\ii}{-1}{\ii},\quad P_0=\eta^{-\sg/4}B_A/(2\sqrt\pi),
 \qquad C_A=\tfrac1{72}\mat1{6\ii}{6\ii}{-1}.
\]
All rotated scalar arguments have absolute argument at most $2\pi/3$.
After factoring out the leading terms the first coefficients for
$\Ai,\Ai'$ are $-5/72,7/72$ in $1/x_A$, with opposite signs
for the growing column. Thus
\begin{equation}\label{Airyexp}
 P_0^{-1}\Psi_A e^{x_A\sg}=I+C_A/x_A+O(|x_A|^{-2}),
 \qquad 72B_A C_A=\mat{-5}{5\ii}{-7}{-7\ii}.
\end{equation}
The scalar expansions with a further term have uniform remainder
$O(|x_A|^{-3})$ in these same sectors. Their coefficients agree
on both sides after the leading powers and exponentials are removed,
as follows by substituting the rotated arguments in the scalar series.

Let $N_{\rm loc}=N(W_*/W)^{\sg/2}$, using the branch close to one.
It has exact jump $J(W)$. The local matrix in the conjugated problem is
\[
 \widetilde P_A=E_A\Psi_A e^{x_A\sg} V_A^{-\sg/2},\qquad
 E_A=J^{-1}N_{\rm loc}J V_A^{\sg/2} P_0^{-1}.
\]
The jump of $P_0$ on the negative ray is $J$. Thus $E_A$ has no jump
and its $O_{n,r}(|t-1|^{-1/2})$ growth makes the singularity removable.
The physical matrix is $P_A=J\widetilde P_AJ^{-1}$. Since $J$ commutes
with $M$ and $JC_AJ^{-1}=-C_A$, the first term of its matching to
$N_{\rm loc}$ is the conjugate of $-C_A/x_A$ by $M e^{\theta\sg}$,
where $e^\theta=\sqrt{W_*}/\D$. In particular, with $\nu=\xi/r$,
\begin{equation}\label{theta}
 \theta=\theta_0+\frac1{6\lambda}
 \left(\frac1{1-\nu^2}-\frac1{1+\nu}\right),\qquad
 \theta_0=\arth\nu+b\,\arth\xi .
\end{equation}
The term with $b$ is used only for $r=1$.
Define the coefficient of $1/n$ by
\begin{equation}\label{A1}
 A_1=-M e^{\theta_0\sg} C_A e^{-\theta_0\sg}M^{-1}/\Phi .
\end{equation}
In the $e_\pm$ basis it is
\begin{equation}\label{Abasis}
 \frac{1}{72\Phi}\mat{12c q}{-a_*^2(7+12q^2)}
 {a_*^{-2}(5+12q^2)}{-12c q},\qquad
 c=\cosh\theta_0,\quad q=\sinh\theta_0.
\end{equation}

All entries are meromorphic at $t=1$, with at most double poles.
The uniform estimate after conjugation requires an additional change of
basis, which we now implement.

\section{Uniform control of the error problem}\label{global}
\begin{proposition}\label{uniform}
There are absolute $C,\lambda_0,n_0$ such that for $b=0$, $s>0$,
$n\ge n_0$ and $nr\ge\lambda_0$,
\begin{align}
 (Y_1)_{11}&=-nm(s)+n[\psi(1+ns)-\log(ns)]
 -\frac r{1+r}+\frac{a(r)}n+E_n(s),\label{target}\\
 \frac{1+r^2}{r^2}a(r)&=\frac{r}{12(1+r^2)}
 +\frac{r}{4(r^2-3)}+\frac1{3(1+r)^2}.\label{afun}
\end{align}
Here $|E_n(s)|\le Cn^{-2}$.
\end{proposition}
 We prove the proposition in the next six subsections. The contour
estimates apply also to $s=0$, $b=0,1$. All norms of jumps are taken
with respect to $|dt|$, using the Frobenius norm for matrices. Constants
may depend on the fixed angles and radii. They do not depend on $r,n$
or on a later integration cutoff.

\subsection{Location of the last node and signs on the lenses}
The variable $u$ of Section~\ref{airy} gives
\[
 w=\frac{\lambda}2\frac{1-d_0u}{1+r^2u},\qquad
 u_m=\frac{1-2m/\lambda}{1-r^2+2mr^2/\lambda}.
\]
For $r<1$ the point $w=0$ is $u=1/d_0$. The last node is $u_1$,
which is at least $1/2$ for $\lambda\ge4$. For $r<1$ their difference is
$2/[\lambda d_0(d_0+2r^2/\lambda)]$. All finite points just described are outside the doubled
disk for $2\epsilon<1/2$. We choose $\epsilon$ sufficiently small
in \eqref{Aphase} before choosing $\lambda_0$.

Write $t=x+\ii y$, $\delta=1-x$, and fix $x_0>0$ small.
For $x_0\le x<1$, $0\le y\le\kappa_0\delta$, $0<\kappa_0\le1$,
differentiation of the arcsine potentials gives
\[
 \partial_y\Re G=\Re\int_{d_0}^1
 \frac{f(v)}{\sqrt t\sqrt{1-vt}}\dd v,\qquad
 \Re\Phi=\Re G-\frac{\pi y}{B(x^2+y^2)}.
\]
The arguments of $t,1-vt$ have opposite signs and absolute values at
most $\pi/2$. The cosine of their half-sum is at least $1/\sqrt2$.
Since $y/x\le\kappa_0/x_0$ and $vy/(1-vx)\le\kappa_0$,
\begin{align*}
 c_*\pi p(x)&\le\partial_y\Re G\le\pi p(x),\\
 c_*&=2^{-1/2}(1+\kappa_0^2/x_0^2)^{-1/4}
                    (1+\kappa_0^2)^{-1/4}.
\end{align*}
For $\delta\ge c_*'r^2$ with any fixed $c_*'>0$, we have
$\delta\le1-vx\le\delta+r^2$, hence
\[
 \frac{2}{3\sqrt{1+1/c_*'}}\delta^{-1/2}
 \le\pi p(x)\le x_0^{-1/2}\delta^{-1/2}.
\]
There is a uniform gap $Bx^2p(x)\le1-\eta_0$ here. Indeed, completing
the density integral to $1/x$ and using the beta substitution in
Section~\ref{phase} shows that the missing fraction is the mass above
$r^2x/(1-d_0x)\le1/(1+c_*')$ for a mixture of the densities
$1/(\pi\sqrt{y(1-y)})$ and $2y/(\pi\sqrt{y(1-y)})$.
One may take
\[
 \eta_0=\frac2\pi\int_{1/(1+c_*')}^1
 \frac{\min(y,1-y)}{\sqrt{y(1-y)}}\dd y>0.
\]
Choose $\kappa_0^2\le\eta_0 x_0^2/2$. On the straight upper lip
$y=\kappa_0\delta$ we obtain
\begin{equation}\label{signs}
 \Re\Phi\le-\frac{\pi\eta_0\kappa_0\delta}{4rx^2}
 \le-\frac{\pi\eta_0\kappa_0\sqrt{c_*'}}4\sqrt\delta,\qquad
 \Re G\ge\frac{2\kappa_0 c_*}{3\sqrt{1+1/c_*'}}\sqrt\delta .
\end{equation}

We specify how to join these segments. Take $c_*'=\epsilon/4$.
In $\epsilon\le |u|\le2\epsilon$ interpolate the argument of the
inverse image of the Airy ray to $\pi-\arctan\kappa_0$ by a smooth
radial cutoff. Its initial angle is $2\pi/3+O(\epsilon)$.
On these angles $-\cos(3\arg u/2)\ge c\sin(\arg u)$.
The analytic factor in \eqref{Aphase} is real on the real axis and
its imaginary part is $O(\epsilon\sin(\arg u))$ by the uniform
derivative bound. This proves $\Re\Phi\le-c_\epsilon r$ on the
connecting arc. Integrate the bound for $\partial_y\Re G$ on a fixed
fraction of the height, using positivity thereafter, to get
$\Re G\ge c_\epsilon r$. Near zero the same derivative is comparable
to $|t|^{-1/2}$ in the first quadrant by its integral formula.
The subtracted term in $\Re\Phi$ is $\pi y/(2r|t|^2)$, so its sign
dominates on a small fixed annulus. Choose $x_0$ and the hard disk
small, and reduce $\kappa_0$ if necessary to join the hard rays to the
straight portions there. For example one may connect as a graph in
$x$ in the annulus, with height between two positive constant
multiples of $x$. Conjugation gives the lower contours.

For $1+c_*'r^2\le x\le R$ use $v\ge1-c_1r^2$ with
$0<c_1<\min(1/2,c_*'/(2R))$. This portion has $dl$-mass at least
$1-\sqrt{1-c_1}$ and $xv-1\ge(x-1)/2$. Its contribution
$2\arch\sqrt{xv}$ proves $\Re G\ge c_R\sqrt{x-1}$ on the axis
and at positive height by monotonicity. On the exposed soft circle
between the sector and the lenses, $|\Im t|\ge c\epsilon r^2$.
For the same portion of the mixture write $vt=\cosh^2(a+\ii b')$,
$a\ge0$. Then $\sin^2 b'\le|vt-1|=O(r^2)$ and
$|\Im(vt)|\le\sinh(2a)|\sin(2b')|/2$. Thus $a\ge c_\epsilon r$,
which suffices for the extra interface with $T$.
Finally $|vt|\le e^{2a}$ and $v\ge l^2$ yield
$\Re G\ge\log|t|-2$ on the tail, uniformly up to $r=1$.

\subsection{Scalar factors and the change of basis}
First remove the conjugation by $\D_\infty^{\sg}$. Let $U_0$ have
columns $e_\pm/\sqrt2$ and set $P=\diag(r^{-1/2},r^{1/2})$.
The final conjugation will be by $P U_0^*$, applied after the
hard-circle correction below. In particular the singular values of
$P U_0^*M$ are $|\xi/r|^{1/2}$ and $|\xi/r|^{-1/2}$.
Writing $d_1=|t-1|$, the condition number near $1$ for
$d_1\ge\epsilon r^2$ is bounded by $C_\epsilon\sqrt{d_1}/r$.
It is bounded on the soft circle.

For $b=0$ write $W_{\rm rat}=2r/(r^2-\xi^2)$ and
$\D_0=\sqrt{2r}/(r+\xi)$. On that circle,
\[
 \frac{W_{\rm rat}}{\D_0^2}=\frac{1+\nu}{1-\nu},\qquad
 \frac{W_*}{W_{\rm rat}}=\exp\frac1{3\lambda(1-\nu^2)},\qquad
 \frac{\D}{\D_0}=\exp\frac1{6\lambda(1+\nu)} .
\]
Here $|\nu|\le2\sqrt\epsilon$, $w=\lambda(1-\nu^2)/2$ stays in a
closed sector about the positive axis and $|w|\asymp\lambda$.
Stirling's formula $\log A(w)=1/(12w)+O(|w|^{-3})$ gives
$W/W_*=1+O(\lambda^{-3})$ there. In \eqref{Airyexp} the error is
$O_\epsilon(\lambda^{-2})$, since $|x_A|\ge c_\epsilon\lambda$.
In \eqref{theta}, replacing $\theta$ by $\theta_0$ costs
$O_\epsilon(\lambda^{-1})$ in the conjugating factors and hence
$O_\epsilon(\lambda^{-2})$ in the jump. The additional
$N_{\rm loc}N^{-1}-I$ costs $O_\epsilon(\lambda^{-3})$ in this basis.
In fact the exposed circle requires a further factor. If
$X_{\rm sat}=T L(\tau)$ and $T$ is used immediately outside, the full
jump before the constant changes of basis is
\[
  (P_A N_{\rm loc}^{-1})(N_{\rm loc}N^{-1})
  (N L(-\tau)N^{-1}),\qquad
  \tau=q_\pm e^{-2nG}D^{-2}.
\]
Thus the remaining factor is estimated using $N$, without a bound
on the separate entries of the analytic Airy prefactor. By the exposed
arc lower bound for $\Re G$ and \eqref{product} below its difference from
identity is $O_\epsilon(e^{-c_\epsilon\lambda})$.
On the remaining band $w\gtrsim nd_1/r$.
The relative jump $J(W)J(W_*)^{-1}$ is diagonal and its conjugation
by the outer matrix therefore costs only the condition number above.
This gives
\begin{equation}\label{strip}
 C\left(\frac r{nd_1}\right)^3\frac{\sqrt{d_1}}r
 =C\lambda^{-3}(d_1/r^2)^{-5/2}.
\end{equation}
Away from both disks the same estimate holds with a larger constant.

On the inclined sector boundaries, $-w$ stays away in angle from the
negative real ray. Indeed $-2rw/n=(t-1)/t-r^2$. For
$t=1+d_1e^{\ii\pi/4}$ with bounded $d_1\ge\epsilon r^2$ its
imaginary part is comparable to $d_1$ and the modulus is at most
$C_\epsilon d_1$. Far out use $-w=ns-n/(Bt)$ and the fixed
angle of $t$. The exposed arcs of the soft circle obey the same
separation by their imaginary parts. Stirling's formula for large
$|w|$ and continuity for bounded $|w|$ now give
$|D|^{-2}\le C(1+|w|)/n$. This bound also holds on the real axis for
$w\le0$. For real $w>0$ use $W^{-1}=w/(nA(w)^2)\le Cw/n$
when $b=0$, since $A(w)\sim(2\pi w)^{-1/2}$ at zero and tends to
one at infinity. In particular division by $D$ at its zeros is avoided.
The lower triangular term in the conjugated jump carries $|\D|^2$.
The relevant product is bounded by
\begin{equation}\label{product}
 |\D|^2\frac{1+|w|}{n}
 \le C\frac{r}{r^2+|\xi|^2}
 \left(\frac1n+\frac{r^2+|\xi|^2}{2r}\right)
 \le C(1+\lambda^{-1}).
\end{equation}
In \eqref{voidjump} use $|E+E^{-1}-2|\le\min(4,4\pi^2w^2)$.

On the left lips $|r^2-\xi^2|\asymp r^2+|\xi|^2$,
$|\Im w|\ge c\lambda$ and the reflection identity bounds both
$D^2/\D^2$ and its inverse. In \eqref{extlip} the upper entry is
controlled by $e^{2n\Re\Phi}$ because
$|c_\pm|\le C e^{-2\pi|\Im w|}$. The lower entry is controlled by
$e^{-2n\Re G}$. Thus near $1$ the inclined and real off-band errors
are at most $C(\sqrt{d_1}/r)e^{-cn\sqrt{d_1}}$.
On the far rays and real tail the bound is
$Cr^{-1}(K/|t|)^{2n}$ for fixed $K$. In particular its integral beyond
$R>K$ is bounded by $CRr^{-1}(K/R)^{2n}/(2n-1)$, and similarly
for the square. Here $r^{-1}\le n/\lambda_0$.
For $s=0,b=1$ the additional factors in \eqref{scalars} and
\eqref{outer} are bounded together with their inverses on the
compact exterior arcs. At infinity $z/\varphi$ is bounded and the
extra $z^{-1}$ in the lower entries only improves the estimate.

\subsection{The error matrix and a correction at zero}\label{correction}
Define $\mathcal R$ as the regional solution of Section~\ref{pole}
times $N^{-1}$ outside the disks, $SP_B^{-1}$ in the hard disk,
and the regional solution times $P_A^{-1}$ in the soft disk.
Set $R=\D_\infty^{-\sg}\mathcal R\D_\infty^{\sg}$. Within the hard disk
the extra jump on the imaginary axis before matching has upper
entry bounded by
\[
 \frac{|2rt|^b e^{2n\Re G}}{\exp(\pi n/(r|t|))-1}.
\]
Here $\Re G=O(\sqrt{|t|})$ by \eqref{hardphase}.
After conjugation by the local matrix this remains
$O(e^{-cn/(r|t|)})$ on reducing $\delta_B$.
Indeed for $|x|\le1$ the series of $I_b,K_b$ give only powers
and logarithms, and for $|x|\ge1$ their sectorial bounds give at most
$C(n/(r|t|))^j e^{Cn\sqrt{|t|}}$ for the matrix and its inverse
with a fixed $j$. The same exponential estimate survives division
by any fixed power of $|t|$.

For fixed $n,s$, near the accumulation point the scalar sum satisfies
\[
 \sum_m\frac{z_m^2/n}{z-z_m}
 =\psi(1+ns)-\psi(1+ns-n/z).
\]
This follows by partial fractions. Multiplication of the masses by
$z_m$ replaces the right side by $z$ times that expression minus
$\sum_m z_m^2/n$. For a polynomial subtract its value at $z$ in the
numerator, leaving a polynomial difference quotient. In the right
half-disk use $\psi(1-w)=\psi(w)+\pi\cot(\pi w)$;
$c_\pm$ cancel the cotangent term up to a constant.
In the left half-disk the large-argument estimate for $\psi(1-w)$
applies directly. Thus after cancelling the common lens factors
$R=O_{n,s}(1+|\log|t||^2)$ at zero. At $w=0$ the original entries
have bounded one-sided limits for fixed $n,s$, since $w\log(-w)\to0$
and the potential has bounded real part there. At the soft endpoint
the local solution and inverse are bounded for fixed parameters.
At other junctions take the sectorwise limits. These facts permit
deletion of small circles at the vertices in Cauchy's formula.

On the hard circle the exterior solution equals $S d_*^{-\sg}(I+E_0)$
where $E_0=O(n^{-3})$ before the final scaling. To see this, use
$d/d_*=1+O(|w|^{-3})$ inside the lens, $D/d_*$ in the left half,
and the reflection formula in the remaining sectors. Here
$|w|\gtrsim n/r$ and the interpolation term outside the lens in the
right half is exponentially small since $|\Im(1/t)|\gtrsim1/\delta_B$.
The algebraic error is diagonal. The other entries are exponentially
small even after scalar conjugation. In particular the jump factors as
$P_B(P^{\rm out})^{-1}[I+NE_0N^{-1}]$ before removal of the
constant diagonal. No large local prefactor acts on $E_0$.
Consequently the jump of $R$ there is
$I+B_1/n+B_2/n^2+O(n^{-3})$. The coefficients in \eqref{B12} have
uniform bounded H\"older norms by continuation to a fixed annulus,
\eqref{hardphase} and \eqref{delta}. Only the remainder may have
sectorwise discontinuities.

On this clockwise circle alone let
$\C f(t)=(2\pi\ii)^{-1}\int f(\tau)(\tau-t)^{-1}\dd\tau$.
Define the auxiliary matrix
\begin{equation}\label{aux}
 H^{(1)}=\C B_1,\quad
 H^{(2)}=\C(B_2+H^{(1)}_- B_1),\qquad
 \mathcal H=I+H^{(1)}/n+H^{(2)}/n^2 .
\end{equation}
The Cauchy boundary maps preserve the fixed H\"older class of exponent
strictly between zero and one, or one can split the Laurent series
on the annulus. Hence $\mathcal H^{\pm1}=I+O(n^{-1})$ up to both
sides. Plemelj's formula gives
$\mathcal H_+-\mathcal H_-J_R=O(n^{-3})$.
For $\widehat R=P U_0^* R\mathcal H^{-1} U_0P^{-1}$ the residual
jump there is $O(1/(rn^3))$. Retaining only $B_1$ would give the
insufficient estimate $O(1/(rn^2))$ by this argument.
Elsewhere the change is a conjugation, and in the scaled basis
$\mathcal H-I=O(1/\lambda)$. This changes the leading Airy term
by $O(\lambda^{-2})$ on the soft circle.

\subsection{Contour norms and the Cauchy operator}
Let $I+V$ be the jump of $\widehat R$, and let
$V_{\rm lead}=P U_0^* A_1 U_0P^{-1}/n$ on the soft circle, zero
elsewhere. The estimates just proved give the following bounds,
up to constant factors:
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Arc & $\|V\|_\infty$ & $\|V\|_2$ & $\|V-V_{\rm lead}\|_1$\\
\midrule
Airy circle & $\lambda^{-1}$ & $r/\lambda$ & $r^2/\lambda^2$\\
Exterior band & $\lambda^{-3}$ & $r/\lambda^3$ & $r^2/\lambda^3$\\
Lips and right rays near $1$ & $e^{-c\lambda}$ &
 $r e^{-c\lambda}$ & $r^2 e^{-c\lambda}$\\
Bessel circle & $1/(rn^3)$ & $1/(rn^3)$ & $1/(rn^3)$\\
\bottomrule
\end{tabular}
\end{center}
The soft circle has length $2\pi\epsilon r^2$. On the straight
portions $|dt|=r^2dy$ for $y=d_1/r^2$. The $p$th powers for
$p=1,2$ in the middle rows are bounded respectively by
\[
 C r^2\lambda^{-3p}\int_\epsilon^\infty y^{-5p/2}\dd y,\qquad
 C r^2\int_\epsilon^\infty y^{p/2}e^{-cp\lambda\sqrt y}\dd y .
\]
For the connecting arcs on the soft side use $|dt|=r^2|du|$
and $|u|\asymp\epsilon$ with bounded arc length in $u$.
The factor $e^{-c\lambda}$ from the exposed circle interface is
also absorbed in the Airy row, since $\lambda^2 e^{-c\lambda}$
is bounded. The remaining
arcs have exponentially small integrals in $n$ by the preceding bounds.
Since $1/(rn^3)=1/(\lambda n^2)$, there is a fixed $K_0$ such that
\begin{equation}\label{norms}
 \|V\|_\infty\le K_0/\lambda,\quad
 \|V\|_2\le K_0/n,\quad \|V-V_{\rm lead}\|_1\le K_0/n^2 .
\end{equation}

\begin{lemma}\label{cauchy}
The negative Cauchy boundary map on the error contour $\Gamma_r$
has $L^2(|dt|)$ norm at most an absolute $K_1$.
\end{lemma}
\begin{proof}
We apply David's maximal truncation estimate
\cite[Sec.~10, Thm.~6, pp.~184--185]{David}. For the kernel $1/z$,
arc length $\nu_{\Gamma}$ on a rectifiable curve, and $p=2$, it bounds the
maximal operator in $L^2(\nu_{\Gamma})$ by
$C_D\|(1+\overline{\nu}_{\Gamma})^{N_D}f\|_2$, where
$\overline{\nu}_{\Gamma}(x)=\sup_{D\ni x}\nu_{\Gamma}(D)/\operatorname{rad}(D)$ over disks.
The constants are independent of the curve.

There are at most $M_0$ Lipschitz graphs of slope at most one after
separate rotations. Indeed the two circles and straight portions
have such partitions. The inverse conformal maps in the fixed $u$
annulus have bounded first and second derivatives, and the first
derivatives are bounded away from zero. The interpolated arcs are
radial graphs $\rho e^{\ii\theta(\rho)}$ of speed at least one with
bounded second derivatives. Thus the total variation of tangent
direction is bounded, unchanged by dilation by $r^2$. Partition at
increments of variation $\pi/4$. The hard end uses a fixed annulus.
A disk of radius $d$ cuts length at most $2\sqrt2 d$ from each graph.
Truncate the rays and traverse all pieces, joining consecutive pieces
by polygonal paths of at most two segments each. The added length in a
disk is at most $4M_0d$, counting multiplicity. Choose the joins to
avoid overlapping subarcs. Extend the density by zero on them and
multiply by the oriented unit tangent on the original arcs.
The resulting curve has $\overline{\nu}_{\Gamma}\le(2\sqrt2+4)M_0$. Restrict the
output to the original arcs. First take compactly supported smooth
densities away from junctions, then increase the truncation radius
and use density. Plemelj's formula on the open arcs proves the claim
with $K_1=1/2+C_D(1+(2\sqrt2+4)M_0)^{N_D}/(2\pi)$.
\end{proof}

\subsection{The coefficient at infinity}
For fixed parameters $\widehat R-I$ is $O_{n,s}(1/t)$ at infinity,
including on the rays by the tail estimates. Here one uses an expansion
at infinity for each fixed $n,s$ first. Within the sector $|q_\pm|$
is bounded for large $|t|$ since $|E^{\mp1}|\le1$ on the respective
sides. At fixed $n,s$, $D$ has a nonzero limit there and $\Re G\ge
\log|t|-2$. Hence the change from $T$ to $X_{\rm sat}$ is
$O_{n,s}(|t|^{-2n})$ throughout the far part of the sector. This
justifies deleting the large closing circle in the Cauchy representation
of $\widehat R-I$. The uniform norm estimates only use the jumps
on the contour. Its minus trace
$f=\widehat R_- -I$ belongs to $L^2$ by Section~\ref{correction}.
The constant identity matrix itself is not square integrable there.
Cauchy's formula gives
\[
 f=\C_-V+\C_-(fV),\qquad
 \widehat R_1=-\frac1{2\pi\ii}\int_{\Gamma_r}(I+f)V\dd t ,
\]
where $\widehat R_1$ is in the $t$ coordinate. One can extract the
coefficient along the negative axis by dominated convergence, since
$V,fV\in L^1$ and the corresponding scaled Cauchy kernel stays bounded.
Take $\lambda_0$ large enough for $K_1K_0/\lambda_0\le1/2$.
The Neumann bound and Cauchy--Schwarz give
\begin{align}
 \|f\|_2&\le2K_1K_0/n,\nonumber\\
 \left\|\int_{\Gamma_r}[(I+f)V-V_{\rm lead}]\dd t\right\|
 &\le (K_0+2K_1K_0^2)/n^2.\label{productbound}
\end{align}
Undoing the scaling costs at most $1/r$ and passage to the $z$
coefficient multiplies by $2r$. Constant diagonal conjugation leaves
the $11$ entry unchanged. The coefficient of $\mathcal H$ adds at
infinity; $H^{(2)}$ contributes $O(r/n^2)$ in $z$. Clockwise
orientation cancels the minus sign of the integral, giving
\begin{equation}\label{rescollect}
 (T_1)_{11}=(N_1)_{11}+\frac{2r}n
 \left[(\Res_0 B_1)_{11}+(\Res_1 A_1)_{11}\right]+O(n^{-2}).
\end{equation}

For $b=0$ the $11$ entry in the original basis from \eqref{Abasis} is
\[
 \frac{(5+12\sinh^2\theta_0)/\xi-(7+12\sinh^2\theta_0)\xi}{144\Phi}.
\]
Put $v=t-1$. At each fixed $r$,
\begin{equation}\label{phiv}
 \Phi=\frac h3v^{3/2}
 \left[1+\frac35\left(\frac{h'}h-\frac12\right)v+O_r(v^2)\right].
\end{equation}
Since $\sinh^2\theta_0=v/r^2+O_r(v^2)$, the residue is
$-h'/(16h^2)+(12/r^2-3)/(48h)$. Only the exact residue uses this
fixed-$r$ Taylor series. The remainder estimate used \eqref{Aphase}.
Together with \eqref{Bres} and \eqref{N11} this gives
\[
 a(r)=-\frac r{6(1+r)^2}
 +2r\left[-\frac1{16h_0}-\frac{h'}{16h^2}
              +\frac{12/r^2-3}{48h}\right].
\]
Substitution from \eqref{hardphase} and \eqref{softphase} reduces
this to \eqref{afun}. Equations \eqref{YtoT} and \eqref{rescollect}
prove Proposition~\ref{uniform}.

\subsection{The cutoff}
All constants in \eqref{productbound} were fixed before choosing $L$.
In particular the constant in \eqref{target} may be taken to be
$(K_0+2K_1K_0^2)/\pi+K_2$ with $K_2$ bounding the contribution
of $H^{(2)}$ after returning to $z$. For $L\ge3\lambda_0$ and
$n\ge\max(n_0,L)$,
\begin{equation}\label{cutoff}
 \min_{0\le s\le n/L}nr(s)=
 \frac L{1+\sqrt{1+(L/n)^2}}\ge\frac L{1+\sqrt2},\qquad
 \left|2n\int_0^{n/L} E_n(s)\dd s\right|\le\frac{2C}L.
\end{equation}
The apparent singularities at zero cancel by
$m(s)+\log(ns)=\log(n(1+r)^2/(2r))-r$.
We will evaluate the complementary range without extending the
small-norm estimate to $\lambda\to0$.

\section{Transition to the Hilbert determinant}\label{transition}
Our second calculation uses only polynomial identities, quadrature and
trace class estimates. Write $H_{n,\alpha}=[(i+j+\alpha)^{-1}]_{0\le i,j<n}$
for $\alpha>0$. We use $\mathsf H_n$ for the scalar determinant at
$\alpha=1$. Define
\[
 \mathsf H_n=\det H_{n,1},\qquad
 \mathcal T_n(\ell)=F_n(n^2/\ell)+n^2\log(n^2/\ell)-\log\mathsf H_n
\]
for $\ell>0$, with $\mathcal T_n(0)=0$.
\subsection{Statement}
\begin{proposition}\label{bridge}
For every fixed $L>0$,
\begin{equation}\label{bridgeformula}
 \sup_{0\le\ell\le L}\left|\mathcal T_n(\ell)+\frac{\ell}2+
                  \frac{\ell^2}{24}\right|=O_L(n^{-2}).
\end{equation}
\end{proposition}
The constant here may grow with $L$. We prove the proposition in
Sections~7.2--7.6.

\subsection{An exact Gram matrix}
Let $\eta_n=\ell/n^2=1/a$, $x_m=(1+m\eta_n)^{-1}$. The moment of order $k$
of $\sum_{m\ge1}\eta_n x_m^2\delta_{x_m}$ is
$a^{k+1}\zeta(k+2,1+a)$. The total power of $a$ in the determinant is
$n^2$. Let $p$ denote the column of shifted orthonormal Legendre
polynomials $p_j(x)=\sqrt{2j+1}\,\mathsf P_j(2x-1)$ for $0\le j<n$,
where $\mathsf P_j(1)=1$. The continuous Gram matrix is $I_n$.
Consequently, with bilinear transpose throughout,
\[
 e^{\mathcal T_n(\ell)}=\det\left(\eta_n\sum_{m\ge1}B(m\eta_n)\right),\qquad
 B(y)=\frac{p((1+y)^{-1})p((1+y)^{-1})^\trp}{(1+y)^2}.
\]
The integral of $B$ over the positive half-line is $I_n$ by
substitution. Abel--Plana summation \cite[Sec.~2.10]{DLMF} gives
the correction to $I_n$ as
\begin{equation}\label{AP}
 -\frac{\eta_n}2 B(0)+\ii \eta_n\int_0^\infty
 \frac{B(\ii \eta_n u)-B(-\ii \eta_n u)}{e^{2\pi u}-1}\dd u .
\end{equation}
For each $n$ the entries are rational with only possible pole at $-1$
and quadratic decay in the closed right half-plane. The negative
half-weight comes from omitting $m=0$. This also gives the asserted
continuous value at $\ell=0$ for fixed $n$.

\subsection{Factorization in coefficient space}
Work on $\ell^2(\N_0)$ and put
\begin{align*}
 t_j&=(j+1/2)/n,&
 q_{jk}&=\prod_{d=0}^{k-1}\left(t_j^2-\frac{(d+1/2)^2}{n^2}\right),\\
 A_{jk}&=\sqrt{2t_j/n}\,2^{-k}q_{jk},&
 b_k(v)&=\frac{(-2v)^k}{(k!)^2}.
\end{align*}
Here $A$ is an $n$-row matrix, unrelated to the scalar $A(w)$ above.
The product is one at $k=0$, zero for $k>j$, and otherwise equals
$(j+k)!/((j-k)!n^{2k})$. The terminating Legendre series yields
\begin{equation}\label{factor}
 n^{-1}p(1-v/n^2)=A b(v).
\end{equation}
Since $0\le q_{jk}\le1$ and $\sum_j2t_j/n=1$, we have
$\|A\|_{\rm HS}^2\le4/3$. Define
\[
 G_{kl}=\frac{2^{-k-l}}{k+l+1},\quad J_n=\diag((-1)^j),\quad
 \mathfrak D=A^\trp A,\quad \mathfrak E=A^\trp J_n A .
\]
In this section $\|\cdot\|_1$ is the trace norm. The matrix $G$ is
the Gram matrix of $2^{-k}\sqrt{2t}\,t^{2k}$ on $[0,1]$, with
trace at most $4/3$.

\begin{lemma}\label{trace}
We have $\|\mathfrak D-G\|_1\le116/n^2$ and $\|\mathfrak E\|_1\le8/n$.
\end{lemma}
\begin{proof}
Telescoping for $k\le j$ gives
$0\le t_j^{2k}-q_{jk}\le n^{-2}\sum_{d<k}(d+1/2)^2\le k^3/n^2$.
For $k>j$ use $t_j^{2k}\le t_j^2\le k^2/n^2$. This includes the
missing columns $k\ge n$. With $m=k+l$ the product error is bounded
by the sum of the two errors. The midpoint rule for $2t^{2m+1}$
has error bounded by $\sup|(2t^{2m+1})''|/(24n^2)$. Therefore
\[
 |\mathfrak D_{kl}-G_{kl}|\le\frac{2^{-m}}{n^2}
 \left(k^3+l^3+\frac{2m(2m+1)}{12}\right).
\]
The two sums of the weighted terms are $104$ and $12$ by the geometric
series. Each matrix unit has trace norm one. For the alternating sum,
$2t_j q_{jk}q_{jl}$ is nondecreasing in $j$ and bounded by two.
Pairing terms from the last one gives $|\mathfrak E_{kl}|\le2^{1-m}/n$.
Summation proves both bounds. In fact $\mathfrak D_{01}-G_{01}=-1/(4n^2)$
and $\mathfrak E_{00}=(-1)^{n-1}/n$, so the two orders differ genuinely.
\end{proof}

\subsection{The operator for one endpoint}
Let $\mathcal K(v)=b(v)b(v)^\trp$ and define
\begin{equation}\label{Sdef}
 S_\ell=-\frac\ell2 \mathcal K(0)+\ii\ell\int_0^\infty
 \frac{\mathcal K(\ii\ell u)-\mathcal K(-\ii\ell u)}{e^{2\pi u}-1}\dd u .
\end{equation}
Define $S_{n,\ell}$ by replacing $\mathcal K(\pm\ii\ell u)$ in this integral by
$(1\pm\ii \eta_n u)^{-2}\mathcal K(\pm\ii\ell u/(1\pm\ii \eta_n u))$.
By \eqref{factor} the correction \eqref{AP} is exactly
$AS_{n,\ell}A^\trp$. We claim
\begin{equation}\label{Sn}
 \sup_{0\le\ell\le L}\|S_{n,\ell}-S_\ell\|_1=O_L(n^{-2}),\qquad
 \sup_{0\le\ell\le L}\|S_\ell\|_1<\infty.
\end{equation}
Indeed $\|b(v)\|_2\le\sum_k(2|v|)^k/(k!)^2\le e^{2\sqrt{2|v|}}$
by the square of the exponential series. This defines an entire vector
function. Since $bb^\trp=b(\bar b)^*$ has trace norm $\|b\|_2^2$,
Cauchy's estimate on circles of radius one yields
$\|\mathcal K(v)\|_1+\|\mathcal K'(v)\|_1\le C_* e^{C_*\sqrt{|v|}}$.
The numerator in \eqref{Sdef} is $O_L(u)$ near zero.
The two arguments in each replacement have modulus at most $\ell u$
and differ by at most $\ell \eta_n u^2$. Also
$|(1\pm\ii \eta_n u)^{-2}-1|\le2\eta_n u$ by integration of the derivative.
The trace norm error in the integrand is thus bounded by
\[
 \frac{C_L}{n^2}\frac{(u+u^2)e^{C_L\sqrt u}}{e^{2\pi u}-1},
\]
integrable at both ends. Differentiating the difference in
\eqref{Sdef} with respect to $\ell$ gives
$\ii u(\mathcal K'(\ii\ell u)+\mathcal K'(-\ii\ell u))$. The resulting integrable majorant without the factor $n^{-2}$ proves local
Lipschitz continuity of $S_\ell$ in trace norm.

By Sylvester's identity,
\begin{equation}\label{oneend}
 e^{\mathcal T_n(\ell)}=\det(I+S_{n,\ell}\mathfrak D)
 =d(\ell)+O_L(n^{-2}),\qquad d(\ell)=\det(I+S_\ell G).
\end{equation}
To justify the finite compression, $\mathfrak D=\Pi_n\mathfrak D\Pi_n$ for the projection
onto the first $n$ coordinates. The operator $I+S_{n,\ell}\mathfrak D$ is
block lower triangular with identity on the second diagonal block.
Apply the finite identity to the first block. For the limit use
\[
 \|S_{n,\ell}\mathfrak D-S_\ell G\|_1
 \le\tfrac43\|S_{n,\ell}-S_\ell\|_1+\|S_\ell\|\,116/n^2
\]
and the determinant inequality \cite[Ch.~3]{Simon}
\[
 |\det(I+U)-\det(I+V)|
 \le\|U-V\|_1\exp(1+\|U\|_1+\|V\|_1).
\]
In particular $d(\ell)\ge0$ by positivity of the finite Gram matrices.
We postpone taking the logarithm.

\subsection{Separation of the two endpoints of a uniform grid}
Fix $\ell>0$ and choose integers $M$ with $\ell_n=n^2/M\to\ell$.
Let $U_{n,M}$ be the determinant in the same basis $p$ for nodes
$m/M$, $1\le m<M$, of mass $1/M$. For $P(x)=p(x)p(x)^\trp$
the finite Abel--Plana correction to $I_n$ is
\begin{align*}
 &-\frac{P(0)+P(1)}{2M}\\
 &\quad+\frac{\ii}{M}\int_0^\infty
 \frac{P(\ii u/M)-P(-\ii u/M)-P(1+\ii u/M)+P(1-\ii u/M)}
 {e^{2\pi u}-1}\dd u .
\end{align*}
The right endpoint gives $AS_{\ell_n}A^\trp$ because the sign of
$P(1-\ii u/M)$ is positive. The identity $p(1-x)=J_np(x)$ gives
$J_n AS_{\ell_n}A^\trp J_n$ at the left endpoint.

For a direct check, the finite Euler--Maclaurin formula gives the
right endpoint as
\[
 -\frac{P(1)}{2M}+\sum_{j\ge1}
 \frac{B_{2j}}{(2j)!M^{2j}}P^{(2j-1)}(1),
\]
where the $B_j$ are Bernoulli numbers and the series terminates.
Substitution of \eqref{factor} gives for $m=k+l$
\[
 (S_\ell)_{kl}=
 \begin{cases}
 -\ell/2,&m=0,\\
 0,&m>0\text{ even},\\
 2^m B_{m+1}\ell^{m+1}/((m+1)(k!)^2(l!)^2),&m\text{ odd}.
 \end{cases}
\]
The same entries follow by integrating the monomials in \eqref{Sdef}
using $m!\zeta(m+1)/(2\pi)^{m+1}$ for the integral of
$u^m/(e^{2\pi u}-1)$, $m>0$, and Euler's formula for even zeta values.

Apply Sylvester's identity to $(A,J_nA)$. With $S=S_{\ell_n}$
we get exactly
\begin{align*}
 U_{n,M}
 &=\det\left[I+\mat S00S\mat{\mathfrak D}{\mathfrak E}{\mathfrak E}{\mathfrak D}\right]\\
 &=\det(I+S(\mathfrak D+\mathfrak E))\det(I+S(\mathfrak D-\mathfrak E)).
\end{align*}
The second equality uses the sum and difference of the two components
and requires no commutativity. Both factors converge to $d(\ell)$ by
Lemma~\ref{trace} and continuity of $S$. In fact for $\ell_n\le L$
the entire function $f(z)=\det(I+S\mathfrak D+znS\mathfrak E)$ is uniformly bounded on
$|z|\le2$ by the trace bounds. Taylor expansion of the even product
$f(z)f(-z)$ at $z=1/n$ gives
$U_{n,M}=d(\ell_n)^2+O_L(n^{-2})$, although convergence suffices.

\subsection{Exact product and the sign of the square root}
Put $N_{\rm g}=M-1$, eventually at least $n$. For counting measure on
$0,\ldots,N_{\rm g}-1$ the squared monic norm of degree $j<N_{\rm g}$ is
\begin{equation}\label{discnorm}
 \frac{(N_{\rm g}+j)!}{(N_{\rm g}-j-1)!(2j+1)\binom{2j}j^2}.
\end{equation}
Here is a proof. Write $x^{\underline j}$ for the falling factorial
and set $Q(x)=x^{\underline j}(x-N_{\rm g})^{\underline j}$. With
$\Delta g(x)=g(x+1)-g(x)$ the polynomial $j!\Delta^j Q/(2j)!$
is monic. In the sum against a test polynomial $g$, shifting indices
in the binomial expansion of $\Delta^j$ gives before normalization
\[
 (-1)^j\sum_{x=j}^{N_{\rm g}-1}Q(x)\nabla^j g(x),\qquad
 \nabla g(x)=g(x)-g(x-1).
\]
Boundary terms vanish at the zeros $0,\ldots,j-1$ and
$N_{\rm g},\ldots,N_{\rm g}+j-1$ of $Q$. This is zero for degree less than $j$.
For $g=x^j$ the normalized answer is
\[
 \frac{(j!)^4}{(2j)!}\sum_{x=j}^{N_{\rm g}-1}\binom{x}{j}\binom{N_{\rm g}+j-1-x}{j}
 =\frac{(j!)^4}{(2j)!}\binom{N_{\rm g}+j}{2j+1}.
\]
The last identity is Vandermonde's convolution. By orthogonality this
is the squared norm and simplifies to \eqref{discnorm}.

The continuous squared monic norm on $[0,1]$ is
$1/[(2j+1)\binom{2j}j^2]$ by the leading coefficient of the shifted
Legendre polynomial. Translation by one preserves the monic norm;
the scaling and mass contribute $M^{-2j-1}$. The ratio of the squared
norms is $(N_{\rm g}/M)^{2j+1}\prod_{k=1}^j(1-k^2/N_{\rm g}^2)$. Multiplying,
\[
 U_{n,M}=(N_{\rm g}/M)^{n^2}\prod_{j=1}^{n-1}(1-j^2/N_{\rm g}^2)^{n-j}.
\]
Now $\sum_{j<n}(n-j)j^2=n^2(n^2-1)/12$. The Taylor remainders
are $O(n^2/M^2+n^6/N_{\rm g}^4)=O_L(n^{-2})$ for bounded $\ell_n$.
Thus $\log U_{n,M}=-\ell_n-\ell_n^2/12+O_L(n^{-2})$, and
\[
 d(\ell)^2=e^{-\ell-\ell^2/12}.
\]
The original positive measure has infinitely many distinct nodes,
so its Gram matrix is positive definite. By \eqref{oneend} the limit
is nonnegative, and the last display excludes zero. Hence
$d(\ell)=e^{-\ell/2-\ell^2/24}$, also valid at zero since $S_0=0$.
For sufficiently large $n$ the left side of \eqref{oneend} is at least
$d(L)/2$ on $[0,L]$. Taking logs costs at most $2/d(L)$ times the
absolute error. This proves Proposition~\ref{bridge}.

\subsection{The regularized tail}
For fixed $n$, $\mathcal T_n(n/s)\to0$ as $s\to\infty$ by the
Riemann sums in Section~7.2. Consequently, at $S=n/L$,
\begin{equation}\label{tail}
 \int_S^\infty\left[2n(Y_1)_{11}+\frac{n^2}{s}\right]\dd s
 =-\mathcal T_n(L)=L/2+L^2/24+O_L(n^{-2}).
\end{equation}
The integral without regularization diverges. Proposition~\ref{bridge}
controls the entire range $s\ge S$ through $\ell=n/s$, with a
constant allowed to depend on $L$.

\section{Evaluation of the constant}\label{constant}
Let $S=n/L$, $r_S=\sqrt{1+S^2}-S$ and define
\[
 I(S)=\int_0^S m(s)\dd s,\qquad
 J_0(S)=\int_0^S\frac{r(s)}{1+r(s)}\dd s,\qquad
 V(S)=2\int_0^S a(r(s))\dd s .
\]
Lemma~\ref{diff}, \eqref{target} and \eqref{cutoff} yield
\begin{align}
 F_n(nS)-F_n(0)
 &=-2n^2 I(S)+2n[\log\Gamma(1+nS)-nS\log(nS)+nS]\nonumber\\
 &\quad-2nJ_0(S)+V(S)+\mathcal E_{n,L},
 \qquad |\mathcal E_{n,L}|\le 2C/L .\label{integrate}
\end{align}
The lower limit in the bracket is zero. Substituting
$ds=-(1+r^2)dr/(2r^2)$ and integrating, with $q=r_S$, gives
\begin{align*}
 I(S)&=S m(S)-\tfrac12\log q+(1-q^2)/4,\\
 2J_0(S)&=1-2\log2-q-\log q+2\log(1+q),\\
 V(S)&=\int_q^1\left(\frac{u}{12(1+u^2)}
    +\frac{u}{4(u^2-3)}+\frac1{3(1+u)^2}\right)\dd u .
\end{align*}
The last integrand has primitive
$\log(1+u^2)/24+\log(3-u^2)/8-1/[3(1+u)]$.
In particular
\[
 V(\infty)=\frac{\log2}{6}-\frac{\log3}{8}+\frac16 .
\]
Using $q=1/(2S)-1/(8S^3)+O(S^{-5})$ gives
\begin{align*}
 2I(S)&=\log(2S)+3/2+1/(24S^2)+O(S^{-4}),\\
 2J_0(S)&=1+\log(S/2)+1/(2S)+O(S^{-2}).
\end{align*}
Stirling's formula in \eqref{integrate} therefore gives
\begin{align}
 F_n(nS)-F_n(0)
 &=-n^2[\log(2S)+3/2]+n[\log(4\pi n)-1]\nonumber\\
 &\quad-L^2/24-L/2+V(\infty)+\mathcal E_{n,L}
   +O(L^4/n^2+L^2/n+L/n).\label{before}
\end{align}
For example the first omitted Stirling contribution has order $1/S$.

Write $G_{\!B}$ for the Barnes function normalized by
$G_{\!B}(1)=1$, $G_{\!B}(x+1)=\Gamma(x)G_{\!B}(x)$.
The Cauchy determinant identity gives
\[
 \mathsf H_n=\frac{\prod_{j=1}^{n-1}(j!)^2}
 {\prod_{i=0}^{n-1}(i+n)!/i!}
 =\frac{G_{\!B}(n+1)^4}{G_{\!B}(2n+1)} .
\]
By the classical expansion \cite[Sec.~5.17]{DLMF}
\[
 \log G_{\!B}(x+1)=
 (x^2/2-1/12)\log x-3x^2/4+(x/2)\log(2\pi)+\zeta'(-1)+O(x^{-2}),
\]
we have
\[
 \log\mathsf H_n=-2n^2\log2+n\log(2\pi)-\tfrac14\log n
 +3\zeta'(-1)+\tfrac1{12}\log2+O(n^{-2}).
\]
Proposition~\ref{bridge} gives the other evaluation
\[
 F_n(nS)=\log\mathsf H_n-n^2\log(nS)-L/2-L^2/24+O_L(n^{-2}).
\]
Subtract \eqref{before}. Both cutoff terms cancel. For each fixed
$L\ge3\lambda_0$ this proves
\[
 \limsup_{n\to\infty}|F_n(0)-M_0(n)-c_0|\le 2C/L,\qquad
 c_0=3\zeta'(-1)+\tfrac1{12}\log2-V(\infty).
\]
The left side is independent of $L$. Now let $L\to\infty$.
This identifies the constant in \eqref{mainlog} for $b=0$ up to an
$o(1)$ error. Section~\ref{fixed} supplies the correction and the rate. No uniformity in unbounded $L$ has been used in
Proposition~\ref{bridge}.

For completeness the uncentered multiplicative constant is
\begin{equation}\label{barnes}
 e^{c_0}=\frac{3^{1/8}\sqrt\pi\,G_{\!B}(1/2)^2}{(2e)^{1/6}}.
\end{equation}
Indeed, pairing $\Gamma(2j+1)\Gamma(2j+2)$ and applying duplication gives
\[
 G_{\!B}(2n+1)=2^{2n^2-n}\pi^{-n}
 \frac{G_{\!B}(n+1/2)G_{\!B}(n+3/2)G_{\!B}(n+1)^2}
 {G_{\!B}(1/2)G_{\!B}(3/2)}.
\]
The constant terms in the preceding expansion give
$2\log G_{\!B}(1/2)=3\zeta'(-1)+(\log2)/12-(\log\pi)/2$,
proving \eqref{barnes}. Taylor expansion at $n+1/2$ gives
$d^{(0)}=2^{1/4}e^{c_0}$ as in \eqref{center}.

\section{Fixed weights and the two types of quotients}\label{fixed}
Throughout this section $s=0$, $r=1$, $t=z/2$. We first work with
the full error $R$ before the auxiliary transformation \eqref{aux}.
The circles now have fixed radii.

\subsection{A second-order expansion with fixed coefficients}
\begin{lemma}\label{hn}
For $b=0,1$, with $e_0=5/12$ and $e_1=1/8$, we have
\begin{align}
 \log h_n(b)&=-(2n+b+2)\log n+2n(1-\log2)-(b+2)\log2\nonumber\\
 &\qquad+\frac{d_b}n+\frac{e_b}{n^2}+O(n^{-3}),&
 d_b&=\frac{b^2}2-b-\frac{13}{12}.\label{hnexp}
\end{align}
\end{lemma}
\begin{proof}
The jump minus identity, denoted by $v$, has expansion
$v=\Delta_1/n+\Delta_2/n^2+O(n^{-3})$ in $L^1,L^2,L^\infty$.
Here the $\Delta_j$ vanish off the circles. At zero they are given
by \eqref{B12}. At one take the expansion \eqref{Airyexp} through
order $x_A^{-2}$ and expand the conjugation \eqref{theta} through
its first derivative for the leading term. More explicitly, if $C_{A,2}$
is the constant second coefficient in the scalar-derived matrix series,
the second matching coefficient is the conjugate by $M e^{\theta_0\sg}$
of
\[
 \frac{JC_{A,2}J^{-1}}{\Phi^2}
 -\frac{\theta_1}{\Phi}[\sg,C_A],
 \qquad \theta_1=n(\theta-\theta_0).
\]
The existence of this constant matrix follows from the scalar power
expansions in the fixed sectors of Section~\ref{airy}.
All these coefficients are independent of $n$. The replacement
$W/W_*$ costs $O(n^{-3})$ on these fixed arcs. Central signs from
$G-H=\pm\ii\pi$ cancel, so no parity dependence is introduced.

Lemma~\ref{cauchy} and the Neumann expansion give
$R_- -I=\C_-\Delta_1/n+O_{L^2}(n^{-2})$. Thus the coefficient of
$t^{-1}$ in $R$ is
\begin{equation}\label{Rtwo}
 -\frac{1}{2\pi\ii}\int
 \left\{\frac{\Delta_1}n+
 \frac{\Delta_2+(\C_-\Delta_1)\Delta_1}{n^2}\right\}\dd t+O(n^{-3}).
\end{equation}
Indeed, for $f=R_- -I$ and $g=\C_-\Delta_1$,
\[
 \|fv-g\Delta_1/n^2\|_1
 \le\|f-g/n\|_2\|v\|_2+n^{-1}\|g\|_2\|v-\Delta_1/n\|_2
 =O(n^{-3}).
\]
The direct error uses the $L^1$ bound in the jump expansion.

The leading $12$ entry of $M$ at infinity in the $t^{-1}$ coefficient is
$\ii/4$. The hard residue in this entry is $\ii(4b^2-1)/(16h_0)$.
Thus for $b=0,1$ the residues are $-3\ii/64,9\ii/64$,
whereas their relative contributions are $-3/16,9/16$.
For the soft residue put $\alpha=b+1$. Here
$\theta_0=\alpha\arth\xi$, $h=4$, $h'=-16/3$. On returning
from \eqref{Abasis} to the standard basis the $12$ entry is
\[
 \frac{-\ii}{144\Phi}\left[
 24\cosh\theta_0\sinh\theta_0+
 \frac{5+12\sinh^2\theta_0}{\xi}+(7+12\sinh^2\theta_0)\xi\right].
\]
Using \eqref{phiv} and $\theta_0=\alpha\sqrt{t-1}+O((t-1)^{3/2})$,
its residue divided by $\ii/4$ is
\[
 \frac{h'}{4h^2}-\frac{12\alpha^2+24\alpha+11}{12h}.
\]
The factor two from $z=2t$ cancels in these relative corrections.
Restoring $\D_\infty^2=2^{-\alpha}e^{1/(6n)}$ and using
\eqref{hT}, \eqref{N12} and \eqref{Rtwo} gives
\[
 d_b=\frac16+\frac{3(4b^2-1)}{16}
       +\frac{h'}{4h^2}-\frac{12\alpha^2+24\alpha+11}{12h}.
\]
This gives the stated $d_b$.

\paragraph{The second coefficient.}
We now evaluate the second integral in \eqref{Rtwo}. For any matrix
$Y$ in the standard basis let $\mathcal J(Y)=4Y_{12}/\ii$.
Write $s_b$ and $q_b$ for the first and second relative corrections
in this entry before restoring $\D_\infty^2$. Thus $s_b=d_b-1/6$.
The coefficient at infinity of a product of two matrices normalized
to $I$ is the sum of their coefficients. Hence no product with the
$t^{-1}$ term of $M$ occurs. In particular
\begin{align}
 h_n(b)&=n^{-2n-b-2}e^{2n(1-\log2)}2^{-b-2}e^{1/(6n)}
 \left(1+\frac{s_b}n+\frac{q_b}{n^2}+O(n^{-3})\right),\nonumber\\
 e_b&=q_b-s_b^2/2.\label{secondnorm}
\end{align}

Use $B_j$ and $A_j$ for the restrictions of $\Delta_j$ to the hard
and soft circles. Write $v=t-1$ locally at the soft edge, and set
\[
 B_1=P/t+U+O(t),\qquad A_1=D/v^2+S/v+V+Wv+O(v^2).
\]
These six letters denote local Laurent coefficients only.
The exterior Cauchy integral of $\Delta_1$ is
$P/t+D/v^2+S/v$. On a clockwise circle the minus trace is the
interior value, obtained by subtracting the local jump. Consequently
\begin{align}
 q_b=\mathcal J\big(&\Res_0 B_2+\Res_1 A_2+(D-S-U)P\nonumber\\
                    &+(P-V)S+(-P-W)D\big).\label{fiveparts}
\end{align}
The last term comes from differentiating the regular factor at
the double pole. In particular the derivative of $P/t$ at $1$ is $-P$.

Here are details of the local coefficient extractions. At the hard
end use $x=\sqrt{-t}$ and at the soft end use $x=\sqrt{t-1}$,
so $x$ in this calculation is independent of $n$. Put $\alpha=b+1$.
The pairs $(\xi,\delta_0)$ and $(\xi,\theta_0)$ are respectively
\[
 \left(\frac{\sqrt{1+x^2}}x,\alpha\arsh x\right),\qquad
 \left(\frac{x}{\sqrt{1+x^2}},\alpha\arsh x\right).
\]
The phases satisfy
\begin{align*}
 H/x&=4/3-2x^2/15+O(x^4),\\
 \Phi/x^3&=4/3-22x^2/15+317x^4/210-1927x^6/1260+O(x^8).
\end{align*}
The first expansion follows from \eqref{hardphase} with $v=l$ in
the mixture. For the second, \eqref{softphase} gives
\[
 \frac{d\Phi}{dx}=\frac{2x^2}{(1+x^2)^2}
 \int_0^1\frac{\sqrt{1+(1-y)x^2}}{\sqrt{1-y}}\dd y .
\]
Expand at zero using $\int_0^1(1-y)^{j-1/2}\dd y=2/(2j+1)$.

For compactness define $\mathcal T(Y)=M e^{\gamma\sg}Y e^{-\gamma\sg}M^{-1}$
with the local $\gamma=\delta_0$ or $\theta_0$. On the hard side use
$B_1=\mathcal T(C_1)/H$ and \eqref{B12}. The hard commutator is
regular by Section~\ref{local}. For the soft side set
\[
 C=JC_AJ^{-1}=-C_A,\qquad
 K=J B_A^{-1}\frac{\diag(385,-455)}{10368} B_A J^{-1}.
\]
Indeed the next scalar coefficient of $\Ai$ is
$(5/72)(77/144)=385/10368$, and differentiation gives
$385/10368-(7/6)(5/72)=-455/10368$ for $\Ai'$.
The even order has the same sign in the growing column. Thus
\[
 A_1=\frac{\mathcal T(C)}{\Phi},\qquad
 A_2=\frac{\mathcal T(K)}{\Phi^2}
       +\frac{x\sqrt{1+x^2}}{6\Phi}\mathcal T([\sg,C]).
\]
In particular the soft commutator contributes to the residue.

For an explicit multiplication rule put $\Pi_\pm=(I\mp\ii J)/2$
and $Y'=e^{\gamma\sg}Ye^{-\gamma\sg}$. Then
\[
 \mathcal T(Y)=\Pi_+Y'\Pi_++\Pi_-Y'\Pi_-
              +\xi\Pi_+Y'\Pi_-+\xi^{-1}\Pi_-Y'\Pi_+.
\]
In these products $e^{\pm\gamma}=(\sqrt{1+x^2}\pm x)^\alpha$
at both ends. Use $P=-[x^{-2}]B_1$, $U=[x^0]B_1$,
and take the coefficients of $x^{-4},x^{-2},1,x^2$ in $A_1$
for $D,S,V,W$. The direct residues are $-[x^{-2}]B_2$ and
$[x^{-2}]A_2$, respectively. Equivalently, using $u=\xi$ at the
soft end gives $v=u^2/(1-u^2)$ and
\[
 \Res_{t=1} A_2(t)=\tfrac12\Res_{u=0}
 \left(A_2(t(u))\,\frac{dt}{du}\right).
\]
The factor $1/2$ occurs because $dv/v=2\,du/u+O(u)\,du$.
It does not enter direct coefficient extraction in $v=x^2$.

Substituting in \eqref{fiveparts} gives the following entries after
applying $\mathcal J$. The soft residue is split into its two terms.
\[
\begin{array}{lrr}
\toprule
 & b=0 & b=1\\
\midrule
 \Res_0 B_2 & 27/64 & -243/128\\
 \Res_1(\mathcal T(K)/\Phi^2) &1009/960&9677/1920\\
 \text{Soft commutator} &-1/6&-1/4\\
 (D-S-U)P&-9/128&45/128\\
 (P-V)S&-59/4032&-5795/4032\\
 (-P-W)D&-943/40320&-6037/40320\\
\midrule
 q_b&115/96&53/32\\
 s_b&-5/4&-7/4\\
\bottomrule
\end{array}
\]
By \eqref{secondnorm}, $e_0=115/96-25/32=5/12$ and
$e_1=53/32-49/32=1/8$.

\end{proof}

\subsection{Consecutive sizes}
Subtract \eqref{hnexp} at $n-1$ from the same formula at $n$.
The difference of the $e_b$ terms is $O(n^{-3})$, and both
remainders are separately $O(n^{-3})$. Expanding $\log(1-1/n)$ gives
\[
 \log(4n^2 h_n(b)/h_{n-1}(b))
 =-\frac{b+1}n+\frac{1/3-(b+2)/2-d_b}{n^2}+O(n^{-3}).
\]
Substitution of $d_b$ gives the polynomial identity
$\beta_b=5/12-b(b-1)/2$. For both weights covered by Lemma~\ref{hn},
$b=0,1$, this gives $5/12$ and proves \eqref{second}.
For any further weight the same conclusion about the polynomial
would require the corresponding expansion \eqref{hnexp}.
This step would not follow from an unspecified $O(n^{-2})$
remainder in the log norm.

\paragraph{The individual corrections.}
Let $m_b=1/12+(b+1)/6+1/8$. Taylor expansion of
$M_b(n+1)-M_b(n)$ gives the first line of \eqref{hnexp}, followed by
\[
 \frac{-1/3-(b+1)/2-1/4}{n}+\frac{m_b}{n^2}+O(n^{-3}).
\]
The numerator of the first term is $d_b$ for both weights.
For $L_n(b)=\log D_n(b)-M_b(n)$ this gives
\[
 L_{n+1}(b)-L_n(b)=(e_b-m_b)n^{-2}+O(n^{-3}).
\]
The differences are summable. Denote the limit of $L_n(b)$ by $c_b$.
Summing from $n$ to infinity, using
$\sum_{j=n}^\infty j^{-2}=n^{-1}+O(n^{-2})$ and
$\sum_{j=n}^\infty j^{-3}=O(n^{-2})$, gives
\[
 L_n(b)=c_b+\frac{m_b-e_b}{n}+O(n^{-2}),\qquad
 \alpha_0=\tfrac38-\tfrac5{12}=-\tfrac1{24},\quad
 \alpha_1=\tfrac{13}{24}-\tfrac18=\tfrac5{12}.
\]
Section~\ref{constant} identifies $c_0$. The difference
$\alpha_1-\alpha_0=11/24$ will also follow from the local solution at zero.

\subsection{Change of weight at fixed size}
Work now with $b=0$. The mean characteristic polynomial identity of
Lemma~\ref{diff} gives
\[
 (-1)^n P_n(0)=n^nD_n(1)/D_n(0).
\]
For $z<0$ near zero, \eqref{PB} and the definition of $S$ give
\[
 S_{11}(z)=(-1)^n\sqrt{2\pi n}\,e^{-n(1-\log2)}P_n(z)e^{-nH}.
\]
The first column of $\Psi_0$ tends to $(1,0)^\trp$ there.
By \eqref{EBzero} the relevant column of $\D_\infty^{-\sg}E_B(0)$
is $\sqrt{2\pi n h_0}\, e_+/2$.
The Cauchy formula gives $R(0)=I+R^{(1)}_{\rm in}(0)/n+O(n^{-2})$
along the negative axis. Indeed on the imaginary segment both
$\|v(t)/t\|_1$ and $\|v(t)/t\|_2$ are exponentially small by
Section~\ref{correction}, and the remaining arcs stay a fixed
distance from zero. The quadratic error follows by the same
$L^2$ product estimate as in \eqref{Rtwo}.

Write $\operatorname{pp}_j$ for the principal part at $t=j$ and
$\operatorname{reg}_0$ for removal of the principal part at zero.
The first-order exterior solution is the sum of the two principal
parts, since the jump is exterior minus interior with clockwise
circles and the solution vanishes at infinity. Thus
\[
 R^{(1)}_{\rm in}(0)=-(\operatorname{reg}_0 B_1)(0)
                       +(\operatorname{pp}_1 A_1)(0).
\]
We need the linear functional $\mathcal L(X)=(1,0)Xe_+$.
In the $e_\pm$ basis $C_1=\smat0p{p-1/2}0$ and $\sg$ interchanges
the two vectors. With $c=\cosh\delta_0$, $q=\sinh\delta_0$,
\[
 \mathcal L(B_1)=\frac{-cq/2+a_*^{-2}[(p-1/2)c^2-pq^2]}H.
\]
Here $a_*^{-2}=u_0+O(u_0^3)$, $\delta_0=u_0+O(u_0^3)$.
The pole annihilates $e_+$, and the contribution with its minus
sign is $-(p-1)/h_0=21/32$.

For $v=t-1$, $\cosh\theta_0=\sqrt{1+v}$ and
$\sinh\theta_0=\sqrt v$. Equation \eqref{Abasis} yields
\[
 \mathcal L(A_1)=\frac{\sqrt{1+v}\,(5+24v)}{72\sqrt v\,\Phi}.
\]
Since $\Phi=(4/3)v^{3/2}(1-11v/10+O(v^2))$, the principal part is
$5/(96v^2)+1/(3v)$. Its value at $t=0$ is $-9/32$.
Finally $\D_\infty=2^{-1/2}e^{1/(12n)}$ and $h_0=4/3$ give
\[
 \frac{\sqrt{h_0}}{2\sqrt2}=\frac1{\sqrt6},\qquad
 \rho=\frac1{12}+\frac{21}{32}-\frac9{32}=\frac{11}{24}.
\]
This proves \eqref{ratio}. Taking logarithms fixes
$c_1=c_0-\tfrac12\log6$ in \eqref{mainlog}, completing both theorems.

\subsection{Comparison of normalizations}\label{compare}
Write $g_*(x)=x^2(3/2-\log(2x))$.
The centered expressions in \cite[eqs.~(3.10)--(3.11)]{GW} use
$D_n(0)$ and $D_{n-1}(1)$. Our equivalent for the latter is
\[
 D_{n-1}(1)\sim\frac{e^{9/8}}{\sqrt6}\,d^{(0)}
 \left(\frac{e^{3/2}}{2n}\right)^{n^2-3/4}.
\]
The coefficients $\alpha_b$ just derived from the norms agree with
the corresponding terms of the centered expansions in \cite{GW}.
Indeed the first correction
inside the centered parentheses for $b=0$ in \cite{GW} is
$1/[24(2n+1)^2]$; the $1/n$ term comes from
$g_*'''(n)(1/2)^3/6=-1/(24n)$. For equal size $n$ the shifted
expression uses $g_*(n+1)+(3/4)\log(2(n+1))$ up to a constant
and terms of order $n^{-2}$. Its coefficient is $-1/3+3/4=5/12$.
The value $5/12$ for $\alpha_1$ in \eqref{mainlog} plays a different
role from $\beta_1=5/12$ in \eqref{second}. The second difference of
$\alpha_b/n$ starts at $2\alpha_b/n^3$.

\subsection{Stieltjes coefficients and the monic recurrence}\label{stieltjes}
Write $\mu=\sum_{m\ge1}m^{-2}\delta_{1/m}$. We use $\ell_j$ for
the positive Stieltjes coefficients to distinguish them from the
constants $c_b$ in Theorem~\ref{main}. Our convention, as a formal
power series at zero, is
\[
 \sum_{k\ge0}\zeta(k+2)z^k
 =\cfrac{\zeta(2)}{1-\cfrac{\ell_1 z}{1-\cfrac{\ell_2 z}{1-\cdots}}}.
\]
Let $\pi_n$ be monic for $\mu$ in the original, unscaled variable,
with $\pi_{-1}=0$, $\pi_0=1$, and write
\[
 \pi_{n+1}(x)=(x-A_n)\pi_n(x)-B_n\pi_{n-1}(x),\qquad B_0=0 .
\]

\begin{corollary}\label{sfcor}
As $n\to\infty$,
\begin{align*}
 \ell_{2n-1}&=\frac1{2n}+\frac1{4n^2}-\frac1{12n^3}+O(n^{-4}),\\
 \ell_{2n}&=\frac1{2n}-\frac3{4n^2}+\frac{11}{12n^3}+O(n^{-4}),\\
 A_n&=\frac1n-\frac1{n^2}+\frac5{6n^3}+O(n^{-4}),\\
 B_n&=\frac1{4n^2}-\frac1{4n^3}+\frac{11}{48n^4}+O(n^{-5}).
\end{align*}
\end{corollary}
\begin{proof}
Split each mass at $x$ equally between $\sqrt x$ and $-\sqrt x$.
For the resulting symmetric measure the monic polynomials $Q_j$
have parity $j$. Their even members are $Q_{2n}(y)=\pi_n(y^2)$,
and the odd members are $y$ times the monic polynomials for $x\,d\mu(x)$
evaluated at $y^2$. This follows by testing against even and odd
monomials. Thus their squared norms $k'_j$ satisfy
$k'_{2n}=h_n(0)$ and $k'_{2n+1}=h_n(1)$.
By orthogonality,
$yQ_j=Q_{j+1}+(k'_j/k'_{j-1})Q_{j-1}$ for $j\ge1$, and $yQ_0=Q_1$.
The ratios are precisely $\ell_j$. Indeed the coefficient of $Q_0$
in $y^{2k}Q_0$ equals $\zeta(k+2)/\zeta(2)$. Iteration counts paths
from height zero back to zero with up-step weight one and down-step
weight $k'_j/k'_{j-1}$ from height $j$. Splitting at the first return
shows that the generating series $F_j$ of excursions above level $j$,
with $z$ marking each pair of steps, satisfies
$F_j=1+z(k'_{j+1}/k'_j)F_{j+1}F_j$. This gives the stated fraction.
Applying the recurrence twice gives, for $n\ge1$,
\[
 A_n=\ell_{2n}+\ell_{2n+1},\qquad
 B_n=\ell_{2n-1}\ell_{2n}=\frac{h_n(0)}{h_{n-1}(0)} .
\]
Here $A_0=\ell_1$. Set $Q(n)=D_n(1)/D_n(0)$. The norm identities give
\[
 \ell_{2n+1}=\frac{Q(n+1)}{Q(n)}=\frac{h_n(1)}{h_n(0)},\qquad
 \ell_{2n}=\frac{h_n(0)}{h_{n-1}(1)} .
\]
Subtracting \eqref{hnexp} for the two weights yields
\[
 \log\ell_{2n+1}=-\log(2n)-\frac1{2n}
                    +\frac{e_1-e_0}{n^2}+O(n^{-3}).
\]
Lemma~\ref{hn} gives $e_1-e_0=1/8-5/12=-7/24$.
As a separate check using only the existence of these coefficients
and the local computation of $\rho$ in \eqref{ratio}, put
$u_n=\log Q(n)-n(1-\log(2n))+\tfrac12\log 6$.
By \eqref{ratio}, $u_n=\rho/n+O(n^{-2})$.
Since the forward difference of $n(1-\log(2n))$ is
$-\log(2n)-1/(2n)+1/(6n^2)+O(n^{-3})$, we have
\[
 u_{n+1}-u_n=(e_1-e_0-1/6)n^{-2}+O(n^{-3}).
\]
Since $u_n\to0$, summation gives
$-u_n=(e_1-e_0-1/6)/n+O(n^{-2})$, hence $e_1-e_0=1/6-\rho=-7/24$.
This uses the fixed coefficients in Lemma~\ref{hn} and avoids
differencing the unspecified error in \eqref{ratio}.
Exponentiation gives
$\ell_{2n+1}=(2n)^{-1}(1-1/(2n)-1/(6n^2)+O(n^{-3}))$.
Replacing $n$ by $n-1$ gives the first expansion. Exponentiating
\eqref{second} for $b=0$ gives the fourth. Division and addition
give the second and third, respectively.
\end{proof}

\paragraph{Comparison with the Oberwolfach report.}
The recurrence printed in \cite[p.~1829]{OWR} has the convention
$a_n=A_n$, $b_n=-B_n$. The two experimental series printed there
admit a different comparison. With $m=2n$ and $k=2n+1$ we obtain
\[
 -\ell_{2n-1}=-m^{-1}-m^{-2}+\tfrac23m^{-3}+O(m^{-4}),\qquad
 -\ell_{2n}=-k^{-1}+2k^{-2}-\tfrac73k^{-3}+O(k^{-4}).
\]
These agree through the displayed orders with the series labelled
$b_n$ and $a_n$, respectively. This comparison of coefficients
does not presume which convention was intended in the report.

\appendix
\section{Numerical checks and reproducibility}\label{numbers}
The computations in this appendix are separate from the proofs.
To avoid forming tiny determinants directly, define the shifted moments
$u_i^{(j)}=\int x^{j+i}P_j(x)\,d\nu(x)$, where $\nu$ is the discrete
measure in the chosen variable and $P_j$ is monic for $\nu$.
The vector starts with the moments $u_i^{(0)}$ and $u_0^{(j)}$
is the squared monic norm. With $u=u^{(j)}$, $v=u^{(j-1)}$ put
\[
 \gamma_j=u_0/v_0,\qquad a=u_1/u_0-v_1/v_0,\qquad
 u_i^{(j+1)}=u_{i+2}-a u_{i+1}-\gamma_j v_{i+2}.
\]
At $j=0$ omit the previous vector and take $\gamma_0=0$.
Indeed, in the monic three-term recurrence the coefficient of $P_{j-1}$
is the negative of the norm ratio when solving for $P_{j+1}$, and the coefficient of $x^{j-1}$ in $P_j$
is $-v_1/v_0$ by orthogonality of $P_j$ to $P_{j-1}$.
Equivalently this follows by expanding $x^j$ in the monic basis.
For the scaled measure of Section~2 the sum of $a$ for $0\le j<n$
is $-(Y_1)_{11}$.
For the shifted nodes the input is
$n^{i+b+1}\zeta(i+b+2,1+ns)$; for the original determinants use
$\zeta(i+b+2)$.

\begin{table}[ht]
\centering\small
\caption{Scaled error $n^2 E_n(s)$ in \eqref{target}.
The three fixed-$r$ columns show absolute values. The other columns
give signed values.}
\begin{tabular}{@{}r rrr rrr r@{}}
\toprule
$n$ & $r=1/4$ & $r=1/2$ & $r=3/4$ & $\lambda=4$ & $\lambda=8$ &
$\lambda=16$ & $r=1-n^{-3}$\\
\midrule
32 & .0001054 & .004161 & .02510 & $1.43\,10^{-6}$ & $1.05\,10^{-4}$ & .004161 & .08119\\
64 & .0001082 & .004205 & .02538 & $8.29\,10^{-9}$ & $1.72\,10^{-6}$ & .0001082 & .08226\\
128& .0001096 & .004227 & .02552 & $-3.58\,10^{-10}$ & $2.05\,10^{-8}$ & .000001866 & .08279\\
\bottomrule
\end{tabular}
\end{table}
Small values of $\lambda$
may be below the threshold in Proposition~\ref{uniform}. As a local
check, using $u=e^{\ii\theta}/8$ at $97$ equally spaced points of
$[-\pi,\pi]$, the largest sampled value of
$|x_A|^2\|P_0^{-1}\Psi_Ae^{x_A\sg}-I-C_A/x_A\|_{\rm F}$
was below $0.085$ for the nine fixed-$r$ cases in the table.
This test uses a $56$-point Gauss--Legendre rule in each variable
after substituting $v=1-y^2$ in the integral for $h$ and integrating
the phase along $u t^2$, $0\le t\le1$.

\begin{table}[ht]
\centering\small
\caption{Scaled transition error $n^2(\mathcal T_n(L)+L/2+L^2/24)$.}
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$&$L=1$&$L=4$&$L=8$\\\midrule
16&0.13111935&5.503661&48.81557\\
32&0.13121733&5.575446&51.33860\\
64&0.13124183&5.593831&52.03009\\
128&0.13124796&5.598456&52.20723\\\bottomrule
\end{tabular}
\end{table}
For the transition calculation use $a^{i+1}\zeta(i+2,1+a)$ with
$a=n^2/L$. We also checked the two endpoint matrices and the exact
product in Section~7.6 in rational arithmetic for all $39$ distinct
pairs $1\le n\le10$, $M\in\{n+1,n+2,2n+3,n^2+1\}$.

For the estimates of $\alpha_b,e_b,\beta_b$ remove the preceding
terms in \eqref{mainlog}, \eqref{hnexp}, \eqref{second}, respectively,
then multiply the residuals by $n,n^2,n^2$. For $\rho$ subtract
$n(1-\log(2n))-\frac12\log6$ from the log ratio and multiply by $n$.
At $n=64,72,\ldots,128$ interpolate each result as a polynomial
of degree at most eight in $1/n$ and evaluate it at zero.
The $\alpha_b$ calculation substitutes the analytic constant from
\eqref{mainlog} at 90 decimal digits. Thus it tests the subleading
coefficients conditional on this input. The $e_b$, $\beta_b$ and
$\rho$ checks use no such input. Using 1650 decimal digits for the
moment arithmetic gives
\[
\begin{array}{c|rrr}
 b&\alpha_b&e_b&\beta_b\\\hline
 0&-0.041666666666667&0.416666666666667&0.416666666666667\\
 1& 0.416666666666667&0.125000000000000&0.416666666666667
\end{array}
\]
The corresponding estimate for $\rho$ is $0.4583333333333333$.
The extrapolation errors are not bounded by the arithmetic precision.
The exact values of $\alpha_b$ and $e_b$ follow from the residue
calculation and summation in Section~\ref{fixed}, independently of these fits.

\paragraph{Checks of the second-order residues.}
We evaluated \eqref{fiveparts} by rational series arithmetic and checked
the full Cauchy integral in \eqref{Rtwo} numerically. For the latter,
the inner integration defining $\C_-\Delta_1$ used clockwise circles
of radius $0.31$. The outer integral used circles of radius $0.18$.
The distinct radii implement the interior trace by analytic continuation
of the coefficient matrices. At $r=1$ the local series and square root
formulas extend on both punctured disks to these radii after cancellation
of the cuts. We used 80-point Gauss--Legendre quadrature for the real
phase integrals, with $l=y^2$ at the hard edge, and 64 and 128 equally
spaced angular samples per circle. In both runs the absolute discrepancies
for $e_0,e_1$ were below $3\cdot10^{-15}$.

\paragraph{A separate check of the constant.}
Using Arb at 600 decimal digits, we evaluated the moment determinants
directly. With $t=2n+1$ we interpolated
\[
 y_n=\log D_n(0)+\tfrac14 t^2(\log t-3/2)-\tfrac14\log 2
 \quad\text{at}\quad x_n=t^{-2}.
\]
For each $m=22,24,26$ the polynomial of degree at most $44-m$
through the data for $m\le n\le44$ was evaluated at zero.
The absolute differences from $c_0$ were approximately
$7.73\cdot10^{-47}$, $4.41\cdot10^{-46}$ and $1.68\cdot10^{-44}$,
respectively. The formula for $c_0$ entered only in this comparison.
The choice of even inverse powers is motivated by the centered
expansion in \cite{GW}. These discrepancies do not bound the
extrapolation error.

\section*{Use of computational tools}
AI assistance was used in developing the arguments, checking algebra,
drafting the manuscript and preparing numerical code. The moment tests
use Arb via python-flint; the finite grid identities use symbolic
rational arithmetic. No numerical fit is used as a proof.

\end{document}